\documentclass[10pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{cite}
\usepackage{enumerate}
\ifdefined\pdftexversion
  \usepackage{microtype}
\fi
\usepackage[
colorlinks=true, linkcolor=blue, citecolor=blue, urlcolor=blue, ]{hyperref}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\theoremstyle{plain}
\newcommand{\E}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\newcommand{\1}{\mathbf1}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathcal F}
\newcommand{\C}{\mathcal C}
\newcommand{\T}{\mathcal T}
\newcommand{\ce}{\overset{c}{\hookrightarrow}}
\DeclareMathOperator{\Lip}{Lip}
\DeclareMathOperator{\dens}{dens}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\Cone}{Cone}
\DeclareMathOperator{\Id}{Id}
\hypersetup{pdfborder={0 0 0},pdfauthor={Gang Cai, Jiaxing Guo, Longfa Sun},
 pdftitle={Lipschitz-free spaces over sets with nonempty interior in arbitrary density}}
\title[Free spaces in arbitrary density]{Lipschitz-free spaces over sets with nonempty interior in arbitrary density}

\author[G. Cai]{Gang Cai}
\address[G. Cai]{School of Mathematical Sciences, Chongqing Normal University, Chongqing 401331, China}
\email{caigang-aaaa@163.com}

\author[J. Guo]{Jiaxing Guo}
\address[J. Guo]{School of Mathematics and Physics, North China Electric Power University, Baoding 071003, China}
\email{jiaxingg38@gmail.com}

\author[L. Sun]{Longfa Sun$^\dag$}
\address[L. Sun]{Hebei Key Laboratory of Physics and Energy Technology, School of Mathematics and Physics, North China Electric Power University, Baoding 071003, China}
\email{sun.longfa@ncepu.edu.cn}

\thanks{$^\dag$ Corresponding author.\\
This work is supported by the National Natural Science Foundation of China (Grant No. 12571141), the
Chongqing Talent Support Program (Grant No. cstc2024ycjh-bgzxm0121), and the Fundamental Research Funds for the Central Universities (Grant No. 2025MS178).}

\date{}
\ifcsname subjclassname@2020\endcsname\else
\expandafter\def\csname subjclassname@2020\endcsname{\textup{2020} Mathematics Subject Classification}
\fi
\begin{document}
\begin{abstract}
Let $X$ be an infinite-dimensional real Banach space of density $\kappa$ and let $\eta>0$. For every subset $R$ of $\kappa^+$ of cardinality at most $\kappa$, we construct an open set $\Omega_R$ that is star-shaped about zero and satisfies
\begin{equation*}
	B_X^\circ\subsetneq\Omega_R\subsetneq(1+\eta)B_X^\circ.
\end{equation*}
We prove that $\F(\Omega_R)$ embeds complementably into $\F(\Omega_S)$ exactly when $R\subseteq S$. This yields $2^\kappa$ pairwise incomparable free spaces under complemented embeddings, the largest possible number for open subsets of $X$. We realize the same order by closed subsets of the unit ball whose only accumulation point is zero. In either family, the union of the indices $R$ for which the corresponding free space embeds complementably into a fixed Banach space of density at most $\kappa$ has cardinality at most $\kappa$. As a consequence, we establish the converse of Kaufmann's theorem: if $X$ is a real Banach space such that $\F(M)\sim\F(X)$ for every $M\subseteq X$ with $\operatorname{int}_X M\neq\varnothing$, then $\dim X<\infty$.
\end{abstract}
\maketitle

\section{Introduction}
How large must a subset $M$ of a Banach space $X$ be for the Lipschitz-free spaces $\F(M)$ and $\F(X)$ to be isomorphic? This question is discussed by Aliaga \cite[Section~1]{A}. We consider subsets with nonempty interior. All Banach spaces are real, and we write $E\sim Z$ for linear isomorphism. If $B_X$ and $B_X^\circ$ denote the closed and open unit balls of $X$, respectively, then Kaufmann's theorem \cite[Corollary~3.3]{K} gives
\begin{equation*}
	\F(B_X)\sim\F(X).
\end{equation*}
Translation and rescaling give the same conclusion for every closed ball of positive radius.

Write $E\ce Z$ if $Z$ contains a complemented subspace isomorphic to $E$. A set $M\subseteq X$ with nonempty interior contains a closed ball of positive radius, and radial retraction onto this ball gives
\begin{equation*}
	\F(X)\ce\F(M).
\end{equation*}
This is the case $p=\alpha=1$ of a result of Albiac, Ansorena, C\'uth and Doucha \cite[Corollary~4.18]{AACD}. In the other direction, the inclusion of $M$ into $X$ always induces a linear isometric embedding of $\F(M)$ into $\F(X)$. Thus for any two subsets of $X$ with nonempty interior the free spaces embed linearly into each other. Can the embeddings be chosen to have complemented ranges?

In finite dimensions, Kaufmann \cite[Corollary~3.5]{K} proved the stronger assertion
\begin{equation*}
	\tag{P}
	\F(M)\sim\F(X)\quad\text{for every }M\subseteq X
	\text{ with }\operatorname{int}_X M\ne\varnothing.
\end{equation*}
Our first result gives the converse.
\begin{theorem}\label{finite}
A Banach space $X$ satisfies \textup{(P)} if and only if $\dim X<\infty$.
\end{theorem}

In infinite dimensions we can also describe how the free spaces in this question compare under complemented embeddings. For general separable Banach spaces this relation is a complete analytic quasi-order, by Ferenczi, Louveau and Rosendal \cite[Theorem~33]{FLR}. For free spaces, H\'ajek, Lancien and Perneck\'a \cite[Corollary~2.3]{HLP} constructed compact metric spaces $K_\alpha$, $\alpha<\omega_1$, homeomorphic to the Cantor set. Their construction implies that $\F(K_\alpha)$ does not embed complementably into $\F(K_\beta)$ when $\beta<\alpha$. Basset \cite{B} obtained uncountably many pairwise non-isomorphic free spaces over countable complete metric spaces. Basset, Lancien and Proch\'azka \cite[Corollary~4.6]{BLP} obtained such a family even for countable complete discrete metric spaces.

Here we fix $X$ in advance and use its norm metric on every set. Its density character is $\dens X=\min\{|D|:D\subseteq X,\ \overline D=X\}$. We identify cardinals with their initial ordinals and denote by $\kappa^+$ the least cardinal strictly larger than $\kappa$. For any set $I$, put
\begin{equation*}
	[I]^{\le\kappa}=\{R\subseteq I:|R|\le\kappa\}.
\end{equation*}
Our main result realizes inclusion on $[\kappa^+]^{\le\kappa}$ by complemented embeddings.
\begin{theorem}\label{many}
	Let $X$ be an infinite-dimensional real Banach space,
	$\kappa=\operatorname{dens}X$, and $\eta>0$.
	There exists a family of open sets $\Omega_R$, indexed by
	$R\in[\kappa^+]^{\leq\kappa}$, with the following properties:
	
	\begin{itemize}
		\item[(a)] Each $\Omega_R$ is star-shaped about zero
		and satisfies
		\begin{equation}\label{balls}
			B_X^\circ\subsetneq\Omega_R
			\subsetneq(1+\eta)B_X^\circ.
		\end{equation}
		Moreover, $M_R:=\overline{\Omega_R}$ is star-shaped
		about zero and satisfies
		\begin{equation*}
			B_X\subsetneq M_R\subsetneq(1+\eta)B_X,
			\qquad
			M_R=\overline{\operatorname{int}_X M_R}.
		\end{equation*}
		
		\item[(b)] For all $R,S\in[\kappa^+]^{\leq\kappa}$,
		\begin{equation}\label{order}
			\F(\Omega_R)\overset{c}{\hookrightarrow}\F(\Omega_S)
			\quad\Longleftrightarrow\quad R\subseteq S.
		\end{equation}
		Furthermore, $\F(\Omega_\varnothing)\sim\F(X)$.
		In particular,
		\begin{equation*}
			\F(\Omega_R)\overset{c}{\hookrightarrow}\F(X)
			\quad\Longleftrightarrow\quad
			\F(\Omega_R)\sim\F(X)
			\quad\Longleftrightarrow\quad R=\varnothing.
		\end{equation*}
		
		\item[(c)] For every Banach space $Z$ of density
		at most $\kappa$,
		\begin{equation}\label{open-count}
			\left|
			\bigcup\left\{
			R\in[\kappa^+]^{\leq\kappa}:
			\F(\Omega_R)\overset{c}{\hookrightarrow}Z
			\right\}
			\right|\leq\kappa.
		\end{equation}
	\end{itemize}
	
	The assertions in \textup{(b)} and \textup{(c)} remain valid
	when each $\Omega_R$ is replaced by $M_R$.
\end{theorem}

To obtain an antichain, choose pairwise distinct ordinals $\xi_\gamma^0,\xi_\gamma^1<\kappa^+$ for $\gamma<\kappa$ and put
\begin{equation*}
	R_f=\{\xi_\gamma^{f(\gamma)}:\gamma<\kappa\}
	\qquad(f\colon\kappa\to\{0,1\}).
\end{equation*}

If $f(\gamma)\ne g(\gamma)$, the pair indexed by $\gamma$ supplies one point of $R_f\setminus R_g$ and one of $R_g\setminus R_f$. Thus \eqref{order} gives $2^\kappa$ pairwise incomparable free spaces. By the ball argument above, any two of them still embed linearly into each other. The antichain has the largest possible number of isomorphism classes, since a base of cardinality $\kappa$ generates at most $2^\kappa$ open sets. By Corollary~\ref{universal} we can also avoid any prescribed family of at most $\kappa$ targets of density at most $\kappa$.

The union in~\eqref{open-count} matters. All the sets $R_f$ lie in a single set $S$ of cardinality $\kappa$, namely the union of the pairs. Thus $\F(\Omega_S)$ has density $\kappa$ and contains complemented copies of all $2^\kappa$ spaces just constructed. For the $\kappa^+$ singleton indices, \eqref{open-count} gives a bound of $\kappa$ on the number of spaces that embed complementably into any one target of density at most $\kappa$.

For nonempty $R$, the failure of a complemented embedding into $\F(X)$ rules out a weak-star continuous bounded linear extension operator for Lipschitz functions on $\Omega_R$ or $M_R$ (Corollary~\ref{extension}). If $X$ fails the bounded approximation property (BAP), all these free spaces fail the BAP as well, by the result of Godefroy and Kalton \cite[Theorem~5.3]{GK} and the complemented embedding of $\F(X)$ (Corollary~\ref{bap}).

The same order can be realized by closed sets with only one accumulation point.
\begin{theorem}\label{count}
Let $X$ be infinite dimensional and $\kappa=\dens X$. There are closed sets $0\in K_R\subseteq B_X$, indexed by $R\in[\kappa^+]^{\le\kappa}$, each having zero as its only accumulation point, such that
\begin{equation}\label{closed-order}
 \F(K_R)\ce\F(K_S)\quad\Longleftrightarrow\quad R\subseteq S.
\end{equation}
For every Banach space $Z$ of density at most $\kappa$,
\begin{equation}\label{bound}
 \left|\bigcup\{R\in[\kappa^+]^{\le\kappa}:\F(K_R)\ce Z\}\right|\le\kappa.
\end{equation}
In particular, the spaces $\F(K_{R_f})$ form an antichain of cardinality $2^\kappa$.
\end{theorem}

\begin{remark}\label{optimal}
In each construction the family indexed by singletons is as large as possible under the following restriction. Write $E_R=\F(\Omega_R)$ or $E_R=\F(K_R)$, and suppose that $\mathcal A\subseteq[\kappa^+]^{\le\kappa}$ satisfies
\begin{equation*}
	|\{R\in\mathcal A:E_R\ce Z\}|\le\kappa
	\qquad\text{whenever }\dens Z\le\kappa .
\end{equation*}
Then $|\mathcal A|\le\kappa^+$. Indeed, for each $\xi<\kappa^+$ the initial segment $I_\xi=[0,\xi)$ has cardinality at most $\kappa$, and $\dens E_{I_\xi}\le\kappa$ since the underlying metric space is a subset of $X$. Taking $Z=E_{I_\xi}$ shows that at most $\kappa$ members of $\mathcal A$ are contained in $I_\xi$. Every $R$ of cardinality at most $\kappa$ is bounded in $\kappa^+$ and hence contained in some $I_\xi$. Taking the union over $\xi$ gives the bound. The singleton indices attain it by~\eqref{open-count} and~\eqref{bound}.
\end{remark}

The counting argument compares finite tuples in the target space, as in Johnson and Szankowski \cite[Section~IV, Lemma~2]{JS}. To choose the tuples we adapt the coloured graphs, longest matching walks and signed measures used by OpenAI \cite[Sections~3--6]{O} to study finite-rank approximation. For each positive integer $p$ we construct metric spaces from two trees and consider operators of norm at most $p$ between their free spaces. Suppose such an operator sends a finite tuple of root evaluations sufficiently close to the corresponding tuple in the target. At each step in the source tree we can then select a nonempty finite set of target successors of the same colour. For trees of decreasing ordinals this forces the source rank to be at most the target rank.

For Theorems~\ref{many} and~\ref{count} we attach countably many ordinal trees to a common root. The colours along each path specify which ordinal to test. For fixed $p$ the tests on a single tuple in the target space then recover the whole sequence of ranks.

For nonempty $R$ the free space in each construction splits into a common summand and an $\ell_1$-sum indexed by $R$. Suppose the space corresponding to an omitted index $i$ embedded complementably into this sum. We could approximate the images of the root evaluations using only finitely many summands and marked nodes. Some interval $[c^i_n,c^i_{n+1})$ would miss all the recorded ranks. Our choice of sequences gives a second realization of these finite data in which the test succeeds for an ordinal greater than $c^i_n$. A contraction carrying the second tuple to the first would transfer this test to the original tuple, contradicting the rank estimate.

Section~\ref{sec:graphs} constructs the graphs and their Hilbert space realizations. Sections~\ref{sec:trees} and~\ref{sec:operators} introduce the tree metrics and prove the operator estimates. In Section~\ref{sec:open} we embed these metrics into $X$ and decompose the free spaces over the open sets. In Section~\ref{sec:ordinals} we choose the ordinal sequences, prove the order and counting assertions for both kinds of sums, and complete the proofs of the main theorems. We conclude with applications to extension operators and the BAP.

\subsection*{Notation and preliminaries}
We have $E\ce Z$ precisely when there are bounded linear operators
\begin{equation*}
	J:E\to Z,\qquad T:Z\to E,\qquad TJ=\Id_E.
\end{equation*}
We then say that $\Id_E$ factors through $Z$ with product of norms $\|T\|\|J\|$.

For a pointed metric space $(M,o)$, let $\Lip_0(M)$ be the space of real-valued Lipschitz functions on $M$ vanishing at $o$, with the Lipschitz constant as norm. The evaluation functionals and the free space are given by
\begin{equation*}
	\delta_x(f)=f(x),\qquad
	\F(M)=\overline{\operatorname{span}}\{\delta_x:x\in M\}\subseteq\Lip_0(M)^*.
\end{equation*}
Then $\|\delta_x-\delta_y\|=d(x,y)$ and $\F(M)^*=\Lip_0(M)$ under the evaluation pairing. A pointed Lipschitz map $f:M\to E$ into a Banach space induces a unique bounded linear operator $\widehat f:\F(M)\to E$ with
\begin{equation*}
	\widehat f\delta_x=f(x),\qquad \|\widehat f\|=\Lip(f)
\end{equation*}
For metric targets we first compose with the evaluation map. Changing the base point, rescaling the metric or passing to the completion preserves the linear isometry class of the free space. By McShane's extension theorem \cite{Mc}, we identify $\F(A)$ with its canonical copy in $\F(M)$ whenever $A\subseteq M$ and the two spaces have a common base point.

\section{Coloured graphs and their Hilbert space realizations}\label{sec:graphs}
\subsection*{Walks in coloured graphs}
Short steps in our Hilbert space realization must give rise to walks in the underlying graph (Lemma~\ref{short}). We also need to distinguish graphs by their labels. If we sample a walk with a bounded number of edges per step, its labels can stay close to those of a nonbacktracking walk in a different graph for only a bounded number of steps (Lemma~\ref{walk}).

For a positive integer $k$, let $\C=\{0,1\}^k$ with the Euclidean metric. The Hamming distance is the squared Euclidean distance. Write $\oplus$ for coordinatewise addition modulo two. Given an edge colouring $c:E(H)\to[k]=\{1,\ldots,k\}$, a walk $v_0,\ldots,v_n$ in $H$ and an initial label $z_0\in\C$, define
\begin{equation*}
	z_{t+1}:=z_t\oplus e_{c(v_tv_{t+1})}\quad(0\le t<n),
\end{equation*}
where $e_i$ is the $i$th unit vector. A walk is nonbacktracking if $v_{t-1}\ne v_{t+1}$ for $0<t<n$. By sampling a walk of length $N$ with at most $b$ edges per step we mean taking the labels
\begin{equation*}
	(z_{h_t})_{t=0}^n,\quad 0=h_0\le\cdots\le h_n=N,\quad h_{t+1}-h_t\le b\quad(0\le t<n).
\end{equation*}

For the random part of the colouring, we first need an estimate for the probability that labels stay close to a prescribed sequence.
\begin{lemma}\label{prob}
Let $r$ be a nonnegative integer and fix $m$-element sets $I_t\subseteq[k]$ for $1\le t\le n$, where $m\ge1$. Choose $Z_0$ uniformly in $\C$ and $i_t$ uniformly in $I_t$, all independently. Put $Z_t=Z_{t-1}\oplus e_{i_t}$. For any Hamming balls $B_0,\ldots,B_n$ of radius $r$,
\begin{equation*}
 \mathbb P\{Z_t\in B_t,\ 0\le t\le n\}
 \le \left(2\sqrt{\frac{r+1}{m}}\right)^n.
\end{equation*}
\end{lemma}
\begin{proof}
On $L_2(\C)$ with normalized counting measure define
\begin{equation*}
 P_I f(z):=\frac1m\sum_{i\in I}f(z\oplus e_i),\quad Q_B f:=\1_B f.
\end{equation*}
Translate the centre of $B$ to zero and write $|z|$ for the number of ones in $z$. Separate the two possible changes in this number by writing
\begin{equation*}
 mP_IQ_B=A_++A_-,
\end{equation*}
where $A_\pm$ retains just the entries $(z,w)$ with $|z|-|w|=\pm1$. A nonzero row of $A_+$ has $|z|\le r+1$, and each contributing $w$ is obtained by changing a one in $z$ to zero. Similarly each column of $A_-$ has at most $r$ nonzero entries. The remaining row and column sums are at most $m$, the number of possible flips.

For a nonnegative matrix $A=(a_{ij})$ with row and column sums at most $R$ and $S$, respectively, Cauchy--Schwarz gives
\begin{equation*}
 \sum_i |(Af)_i|^2\le R\sum_{i,j}a_{ij}|f_j|^2\le RS\sum_j|f_j|^2.
\end{equation*}
Taking $(R,S)=(r+1,m)$ for $A_+$ and $(m,r)$ for $A_-$ gives
\begin{equation*}
 \|P_IQ_B\|\le\frac{\sqrt{(r+1)m}+\sqrt{mr}}{m}
 \le 2\sqrt{\frac{r+1}{m}}.
\end{equation*}
Conditioning successively on the labels gives
\begin{equation*}
 \mathbb P\{Z_t\in B_t,\ 0\le t\le n\}
 =\langle\1,Q_{B_0}P_{I_1}Q_{B_1}\cdots P_{I_n}Q_{B_n}\1\rangle.
\end{equation*}
The result follows by applying the estimate to each $P_{I_t}Q_{B_t}$, since $\|\1\|_2=1$ and $\|Q_{B_0}\|\le1$.
\end{proof}

To count the walks to which we apply Lemma~\ref{prob}, we need a graph whose order grows at most exponentially with the prescribed girth. We give the switching argument (cf.~\cite[Satz~1]{ES}).

\begin{lemma}\label{girth}
For integers $\Delta,n\ge3$ there is a connected simple $\Delta$-regular graph of girth greater than $n$ on at most $\Delta^{3n}$ vertices.
\end{lemma}
\begin{proof}
Set $N=2\Delta^{n+2}+2$. Among all simple graphs on $N$ vertices with maximum degree at most $\Delta$ and girth greater than $n$, choose $H$ with the most edges. Call $x$ deficient if $d(x):=\Delta-\deg_H(x)>0$. If any vertex is deficient, then
\begin{equation*}
 \sum_{x\in V(H)}d(x)=N\Delta-2|E(H)|\ge2
\end{equation*}
by parity. Choose deficient vertices $u,v$, allowing $u=v$ if $d(u)\ge2$. Every deficient vertex other than $u$ is within distance $n-1$ of $u$. Otherwise we could join it to $u$ without creating a cycle of length at most $n$.

Since
\begin{equation*}
 |B_H(u,n+1)\cup B_H(v,n+1)|
 \le 2\sum_{j=0}^{n+1}\Delta^j<N,
\end{equation*}
we can choose $w$ outside these two balls. It has degree $\Delta$. Choose a neighbour $z$ of $w$ and replace $wz$ by $uw$ and $vz$. The degree constraint holds also when $u=v$, and
\begin{equation*}
 \dist_H(\{u,v\},\{w,z\})\ge n+1.
\end{equation*}
By this distance estimate, any cycle containing just one new edge has length greater than $n$. If a cycle contains both, deleting them leaves either paths from $u$ to $z$ and from $v$ to $w$, or paths from $u$ to $v$ and from $w$ to $z$. In the first case the same estimate applies. In the second the first path may be trivial, but the second has length at least $n$, since adjoining $wz$ gives a cycle in $H$. We have thus added one edge without violating either condition, contrary to maximality. Hence $H$ is regular of degree $\Delta$. Any component will do, since $N\le\Delta^{3n}$.
\end{proof}

Fix integers $\Delta\ge3$, $D\ge1$ and a real $W\ge1$. To compare labels at distance at most $W$ with at most $D$ edges per sampling interval, put
\begin{equation*}
 C:=W+D,\quad a:=\lceil4C^2\rceil+2,\quad b:=a+D,\quad r:=\lceil C^2\rceil.
\end{equation*}
We first treat comparisons with earlier graphs in the sequence.
\begin{lemma}\label{graphs}
There are a positive integer $k$, a strictly increasing sequence of integers $n_j>2a+D$ and finite connected simple $\Delta$-regular graphs $H_j$ of girth greater than $n_j$ with edge colourings $c_j:E(H_j)\to[k]$ such that the following hold.
\begin{itemize}
\item[(a)] On every nonbacktracking walk of length at most $2a$ all colours are distinct.
\item[(b)] Let $(z_t)_{t=0}^{n_j}$ label a nonbacktracking walk in $H_j$. Suppose that $(w_t)_{t=0}^{n_j}$ is constant in $\C$ or is sampled from a walk in some $H_i$, $i<j$, with at most $b$ edges per step. For all choices of the initial labels,
\begin{equation*}
 \max_{0\le t\le n_j}\|z_t-w_t\|_2>C.
\end{equation*}
\end{itemize}
\end{lemma}
\begin{proof}
We use two components for each colour, one to ensure (a) and one chosen at random for (b). Call two distinct edges conflicting if they lie on a simple path of length at most $2a$. Every edge conflicting with a given edge has an endpoint within distance $2a$ of one of its endpoints. Thus a greedy colouring with
\begin{equation*}
 q=1+2\Delta\sum_{l=0}^{2a}\Delta^l
\end{equation*}
colours separates all conflicting pairs. Set $B=(\Delta+1)^b$ and choose a positive integer $m$ so large that
\begin{equation*}
 \theta:=2\sqrt{\frac{r+1}{m}},\quad \Delta^4B\theta<\frac12.
\end{equation*}
Identify $[k]$ with $[q]\times[m]$, where $k=qm$. Once the first $j-1$ coloured graphs have been chosen, take $n=n_j$ larger than $2a+D$ and all earlier $n_i$ so that
\begin{equation}\label{union}
 2^{2k}\Big(1+\sum_{i<j}|V(H_i)|\Big)(\Delta^4 B\theta)^n<1.
\end{equation}
Choose $H_j$ by Lemma~\ref{girth}. Use the greedy colouring for the first component of each edge colour and choose the second components independently and uniformly in $[m]$. Any nonbacktracking walk of length at most $n$ is simple, since its first repeated vertex would give a cycle of length at most $n$. This proves (a).

To prove (b), fix a nonbacktracking walk of length $n$ in $H_j$. Its edges are distinct. Hence if $i_t$ is the first component on the $t$th edge, the colours are independent and uniform on the respective sets
\begin{equation*}
 I_t=\{i_t\}\times[m]\quad(1\le t\le n).
\end{equation*}
Fix a comparison sequence $(w_t)$. For each $z\in\C$, start the walk at label $z_0=z$ and consider the event
\begin{equation*}
 E_z=\{\|z_t-w_t\|_2\le C,\ 0\le t\le n\}.
\end{equation*}
On $E_z$ each $z_t$ belongs to the Hamming ball of radius $r$ about $w_t$. Take $Z_0$ uniform in $\C$ and independent of the edge colours. Writing $\mathbb P_{\mathrm e}$ for probability over these colours, we obtain by Lemma~\ref{prob}
\begin{equation*}
 \mathbb P_{\mathrm{e}}\Big(\bigcup_{z\in\C}E_z\Big)
 \le\sum_{z\in\C}\mathbb P_{\mathrm{e}}(E_z)
 =2^k\mathbb P_{\mathrm{e},Z_0}(E_{Z_0})
 \le 2^k\theta^n.
\end{equation*}
The number of source walks is at most $|V(H_j)|\Delta^n\le\Delta^{4n}$. From each vertex the segment between successive samples can be chosen in at most $\sum_{\ell=0}^b\Delta^\ell\le B$ ways. Including constant sequences and all initial labels, we obtain at most
\begin{equation*}
 2^k\left(1+B^n\sum_{i<j}|V(H_i)|\right)
 \le 2^k\left(1+\sum_{i<j}|V(H_i)|\right)B^n
\end{equation*}
comparison sequences. Multiplying the two counts by $2^k\theta^n$, we see from \eqref{union} that the probability of failure in (b) is less than one.
\end{proof}

We next remove the restriction on the order of the graphs, using the original parameters $W,D$.
\begin{lemma}\label{walk}
For $i\ne j$, suppose a nonbacktracking walk in $H_i$ has labels $z_0,\ldots,z_N$ and a walk in $H_j$ sampled with at most $D$ edges per step has labels $y_0,\ldots,y_N$ satisfying
\begin{equation*}
 \|z_t-y_t\|_2\le W\quad(0\le t\le N).
\end{equation*}
With the parameters fixed above, $N$ has an upper bound depending only on $i,j$, uniformly in the initial labels. If $(y_t)$ is constant, then $N<n_i$.
\end{lemma}
\begin{proof}
Lemma~\ref{graphs}(b) gives $N<n_i$ when $(y_t)$ is constant or $i>j$, since $W\le C$ and $D\le b$. It remains to treat $i<j$. We shall extract a nonbacktracking walk in $H_j$ and compare it with samples from the walk in $H_i$.

Insert repetitions of vertices so that each sampling interval in $H_j$ comprises exactly $D$ steps. Consider the tree whose vertices are finite nonbacktracking walks from the starting vertex in $H_j$, each joined to its extensions by one edge. Lift the walk to this tree, starting at the trivial walk. At each step append the new edge, deleting the last edge instead if it is reversed, and stay put at repetitions. Denote the lift by $v_0,\ldots,v_{DN}$. Give each tree vertex $v$ the label $\ell(v)$ obtained by starting at $y_0$ and flipping along the path from the root. Since two identical flips cancel, $\ell(v_{Dt})=y_t$.

At any tree vertex the incident edges project bijectively onto those incident to its endpoint in $H_j$. Thus simple paths project to nonbacktracking walks. For $t(h)=\lfloor h/D\rfloor$ there are at most $D$ flips between times $Dt(h)$ and $h$, so
\begin{equation}\label{lift}
 \|\ell(v_h)-z_{t(h)}\|_2\le D+W=C.
\end{equation}

To control the time lost in passing to a simple path, we claim that every return $v_l=v_h$, $l<h$, has duration less than $aD$. Indeed, if $aD\le h-l\le2aD$, then $a\le t(h)-t(l)\le2a$. All flips in this interval of the walk in $H_i$ have distinct colours by Lemma~\ref{graphs}(a). Hence \eqref{lift} gives
\begin{equation*}
 2C\ge\|z_{t(h)}-z_{t(l)}\|_2=\sqrt{t(h)-t(l)}\ge\sqrt a>2C.
\end{equation*}
A shortest return of duration at least $aD$ would therefore have duration greater than $2aD$. An intermediate visit to its starting vertex would split it into two shorter returns, one of duration greater than $aD$. Thus it must leave and return through the same neighbour, since the lift lies in a tree. But then $v_{l+1}=v_{h-1}$ and $h-l-2\ge2aD-1\ge aD$, again contradicting minimality.

Let $w_0,\ldots,w_m$ be the simple path from $v_0$ to $v_{DN}$ and $h_l$ the last visit to $w_l$. Then $h_0<aD$ and $h_m=DN$. For $l<m$, any step from $w_l$ other than a step to $w_{l+1}$ forces another visit to $w_l$ before reaching $w_m$. Hence $v_{h_l+1}=w_{l+1}$, and
\begin{equation*}
 0\le h_{l+1}-(h_l+1)<aD,\quad
 DN=h_0+\sum_{l=0}^{m-1}(h_{l+1}-h_l)<aD(m+1).
\end{equation*}
Combining these estimates with \eqref{lift} at $h=h_l$ gives
\begin{align*}
 \|\ell(w_l)-z_{t(h_l)}\|_2&\le C &&(0\le l\le m),\\
 0\le t(h_{l+1})-t(h_l)&\le a\le b &&(0\le l<m).
\end{align*}
Since $t(h_0)$ may be positive, start the subwalk in $H_i$ at that time with initial label $z_{t(h_0)}$ and sample it at the times $t(h_l)$. If $m\ge n_j$, these samples contradict Lemma~\ref{graphs}(b) applied to the projection onto $H_j$ of the first $n_j$ edges of the simple path. Thus $m<n_j$ and $N<a(m+1)\le a n_j$.
\end{proof}

\subsection*{Hilbert space realizations}
The first coordinate represents the cube label. To recover walks from short steps, we record in a second coordinate the edges traversed an odd number of times.

Fix $0<s\le L/10$, $L\le K/100$ and an integer $\Delta\ge3$. A single bit flip will move a label by $s$. We call steps of length less than $2L$ short and compare labels at distance at most $2K$. Apply Lemmas~\ref{graphs} and~\ref{walk} with
\begin{equation*}
 D:=\left\lceil8\left(\frac{L}{s}\right)^2\right\rceil,\quad W:=\frac{3K}{s}.
\end{equation*}
The cube dimension $k$ is independent of how many graphs we select for our finite list.

\noindent\emph{Labels on a sphere.}
For $B\ge s$ choose unit vectors $u_0,u_1$ in a Euclidean plane such that
\begin{equation*}
 \langle u_0,u_1\rangle=1-\frac{s^2}{2B^2}.
\end{equation*}
For a finite set $E$ and $z\in\{0,1\}^E$, define a vector in the Euclidean tensor product by
\begin{equation*}
 P_B(z):=B\bigotimes_{e\in E}u_{z_e}.
\end{equation*}
Its norm is $B$. If $z,w$ differ in $h$ places, then
\begin{align}
 \|P_B(z)-P_B(w)\|^2
 &= 2B^2\left[1-\left(1-\frac{s^2}{2B^2}\right)^h\right],\label{tensor}\\
 \frac{s^2h}{1+\frac{s^2h}{2B^2}}
 &\le \|P_B(z)-P_B(w)\|^2\le s^2h.\label{tensorbound}
\end{align}
Indeed, the inner product of the two tensors is the product of the inner products of their factors, which gives \eqref{tensor}. To obtain \eqref{tensorbound}, apply Bernoulli's inequality to $1-t$ and $1+t$ with $t=s^2/(2B^2)$, so that
\begin{equation*}
 1-ht\le(1-t)^h\le(1+t)^{-h}\le(1+ht)^{-1}.
\end{equation*}
By \eqref{tensor}, a single flip gives the least nonzero distance, namely $s$.

For the first coordinate put $\lambda=P_{4K}$ on $\C$. To approximate these labels by a separated family, choose a maximal $2L$-separated subset $A$ of $\lambda(\C)$. By maximality there is a map $a:\C\to A$ with
\begin{equation*}
 \|\lambda(z)-a(z)\|\le2L,\quad a(z)=\lambda(z)\ \text{if }\lambda(z)\in A.
\end{equation*}
Let $\nu$ be the distribution of $a(z)$ for uniform $z\in\C$. All these labels have norm $4K$.

\noindent\emph{Graph vectors.}
Fix a vertex $v_*$ of $H_j$ and put $E=E(H_j)$. For $\omega\subseteq E$ let $\partial\omega$ be the set of vertices of odd degree in $\omega$. Writing $\triangle$ for symmetric difference, we define a graph $G_j$ with vertex set
\begin{equation*}
 V(G_j):=\{(v,\omega):\omega\subseteq E,\
 \partial\omega=\{v_*\}\triangle\{v\}\}.
\end{equation*}
For each $e=vw$ join $(v,\omega)$ to $(w,\omega\triangle\{e\})$. This changes the parity of the degrees at $v,w$ alone, so the second vertex also belongs to $G_j$. The graph contains $(v_*,\varnothing)$. Projection onto $H_j$ maps each neighbourhood bijectively onto the corresponding neighbourhood. Thus $G_j$ is $\Delta$-regular and nonbacktracking walks project to nonbacktracking walks. The set $\omega$ determines $v$.

For each selected $j$ and shift $b\in\C$ take a copy of $G_j$. To $x=(v,\omega)$ assign
\begin{equation}\label{vector}
 g_{j,b}(x):=(\lambda(z_b(x)),P_{4L}(\1_\omega)),\quad
 z_b(x):=b\oplus\bigoplus_{e\in\omega} e_{c_j(e)}.
\end{equation}
Use the same first summand for all copies and mutually orthogonal second summands for distinct $(j,b)$. Denote the resulting Hilbert space by $E'$ and the projection onto the first summand by $\pi$. Let $Q$ consist of zero, the points of $A$ in the first summand and the vectors
\eqref{vector}. A graph vector has type $j$. Zero and the points of $A$
have no type, and $0\notin A$.

The next lemma relates short steps in $Q$ to walks in the underlying graph.
\begin{lemma}\label{short}
The set $Q\subseteq5KB_{E'}$ is $s$-separated. Adjacent vertices in a copy are at distance $\sqrt2\,s$ and their labels at distance $s$. Moreover,
\begin{equation}\label{near}
 \|g_{j,b}(x)-a(z_b(x))\|\le5L.
\end{equation}
A sequence in $Q$ with successive distances less than $2L$ is constant at zero or at a point of $A$, or stays in a single copy $(j,b)$. In the last case its cube labels are sampled from a walk in $H_j$ with at most $D$ edges per step.
\end{lemma}
\begin{proof}
Every graph vector has squared norm $16(K^2+L^2)<25K^2$. Distinct vertices in the same copy have different edge sets, so their second components are at distance at least $s$. Along an edge exactly one bit changes in each component, giving squared distance $s^2+s^2$. By orthogonality the distance between different copies is at least $4\sqrt2\,L$ and the distance from any copy to $A\cup\{0\}$ is at least $4L$. Since $A$ is $2L$-separated and its points have norm $4K$, this proves the separation and the alternatives for a sequence of short steps. Moreover,
\begin{equation*}
 \|g_{j,b}(x)-a(z_b(x))\|^2\le(2L)^2+(4L)^2<25L^2,
\end{equation*}
as required in \eqref{near}.

It remains to recover a walk. For a short step in one copy put $h=|\omega\triangle\tau|$ for the two edge sets. By \eqref{tensorbound} with $B=4L$,
\begin{equation*}
 \frac{s^2h}{1+\frac{s^2h}{32L^2}}<4L^2,\quad h<8\left(\frac{L}{s}\right)^2\le D.
\end{equation*}
The girth exceeds $D$, so the differing edges form a forest. If $v,w$ are the projected endpoints, addition of degrees modulo two gives
\begin{equation*}
 \partial(\omega\triangle\tau)=\partial\omega\triangle\partial\tau
 =\{v\}\triangle\{w\}.
\end{equation*}
If $h>0$, every nontrivial component has at least two leaves, and any branching would give at least three. Since every leaf belongs to $\partial(\omega\triangle\tau)$, the differing edges form a single path from $v$ to $w$. Traversing it changes $\omega$ to $\omega\triangle(\omega\triangle\tau)=\tau$ and, by \eqref{vector}, produces the prescribed flips. If $h=0$, we use the trivial path. Concatenating these paths gives the required walk.
\end{proof}

We can now use Lemma~\ref{walk} to distinguish graph types by their first coordinates.
\begin{lemma}\label{incompatible}
Fix a type $i$ and shift $b$. There is a uniform bound on the length of a nonbacktracking walk $(x_t)$ in $G_i$ admitting points $q_t\in Q$ of another type or of no type with
\begin{equation*}
 \|q_t-q_{t+1}\|<2L,\quad
 \|\lambda(z_b(x_t))-\pi(q_t)\|\le2K.
\end{equation*}
\end{lemma}
\begin{proof}
The label norm $4K$ excludes zero. By Lemma~\ref{short}, $\pi(q_t)=\lambda(y_t)$ with $(y_t)$ constant or sampled from a walk in some $H_j$, $j\ne i$, with at most $D$ edges per step. Put $h=\|z_b(x_t)-y_t\|_2^2$. By \eqref{tensorbound} with $B=4K$ we obtain
\begin{equation*}
 \frac{s^2h}{1+\frac{s^2h}{32K^2}}\le 4K^2,
 \quad s^2h\le\frac{32}{7}K^2<9K^2.
\end{equation*}
Thus $\|z_b(x_t)-y_t\|_2\le 3K/s=W$. Along each edge of $G_i$ the edge set changes by toggling that edge, so \eqref{vector} gives the prescribed flips on the projected nonbacktracking walk. Lemma~\ref{walk} now applies, and we take the maximum over the finite list of types.
\end{proof}

\section{Metric spaces on coloured trees}\label{sec:trees}
Fix a positive integer $p$. We shall construct $M_p(T)$ with the same finite set of root labels for every tree $T$. At level $n$ a graph type records both the colour of the next edge and the label at level $n+1$. Thus distinguishing graph types will allow us to follow edges of the same colour in two trees.

\subsection*{Choice of scales and graph types}
The radii $r_n$ separate nodes and $K_n,L_n,s_n$ are the graph scales of Section~\ref{sec:graphs}. For the errors at successive levels take $\eps_n=2^{-n-8}$ for $n\ge0$. Start with $r_0=1$, $K_0=r_0/16$ and put
\begin{equation}\label{radii}
 r_{n+1}:=\min\left\{\frac{\eps_nK_n}{100p},\frac{s_{n-1}}{100}\right\},\quad
 K_{n+1}:=\frac{r_{n+1}}{16},
\end{equation}
\begin{equation}\label{scales}
 L_n:=\frac{\eps_nK_{n+1}}{100p},\quad
 s_n:=\frac{\eps_nL_n}{10p},
\end{equation}
omitting the second term in the minimum for $n=0$. It follows from \eqref{radii} and \eqref{scales} that
\begin{equation}\label{tail}
 r_{n+1}\le \frac{r_n}{100},\quad r_{n+2}\le \frac{s_n}{100}.
\end{equation}
Thus $s_n\le L_n/10$, $L_n\le K_n/100$ and $s_n=\eps_n^2K_{n+1}/(1000p^2)$ decreases with $n$. We choose the degree large enough to offset the total variation estimate in Section~\ref{sec:operators} when averaging over neighbours. Put
\begin{equation*}
 V_n:=1+\frac{2p}{s_{n+1}}
 \quad\text{and choose integers }\Delta_n\ge\frac{20V_n}{\eps_n}.
\end{equation*}

Apply Section~\ref{sec:graphs} with $s_n,L_n,K_n,\Delta_n$ to obtain $\C_n,\lambda_n,A_n,a_n$ and $\nu_n$ at every level. By Lemma~\ref{graphs}, the cube $\C_n$ and hence the labels in $A_n$ can be chosen before we specify the number of types. We may therefore use the first $2|A_{n+1}|$ types at level $n$, indexed by $(c,a)\in\{0,1\}\times A_{n+1}$. Write $E_n,Q_n,\pi_n$ for the resulting space, finite set and projection. All choices depend only on $p$.

\subsection*{The tree and its metric}
Let $T$ be a rooted tree with no infinite branch. All nodes have finite depth and all edges have colours in $\{0,1\}$. Several children of a node may have the same incoming colour. We compare paths by their nodes, even when the colours agree. If $v\ne w$, let $j(v,w)$ be the first depth at which their paths from the root differ, counting a missing node as a difference. The formula
\begin{equation*}
 \rho(v,w)=
 \begin{cases}
 0,&v=w,\\
 r_{j(v,w)},&v\ne w
 \end{cases}
\end{equation*}
defines an ultrametric. Indeed, agreement through a fixed depth is transitive, so for three distinct nodes
\begin{equation*}
 j(v,w)\ge\min\{j(v,u),j(u,w)\}.
\end{equation*}
Since the radii decrease, $\rho(v,w)\le\max\{\rho(v,u),\rho(u,w)\}$. A rooted subtree is a subset containing the root and closed under taking predecessors.

We will use the ordinal trees
\begin{equation*}
 \T_\alpha=\{(\alpha_0,\ldots,\alpha_m):m\ge0,\
 \alpha_0=\alpha,\ \alpha_0>\cdots>\alpha_m\},
\end{equation*}
ordered by extension, with all edges of colour zero. The rank of a node is its final ordinal. A node of rank $\gamma$ has a child of each rank $\beta<\gamma$ and no other children. Write $M_{p,\alpha}=M_p(\T_\alpha)$ for the special case of the construction below.

To define $M_p(T)$, we specify for each point $x$ a node $\tau(x)$ and coordinates $q_i(x)\in Q_i$, with $q_i(x)=0$ beyond the depth of $\tau(x)$. At each node $v$ of depth $n$ we include precisely the following points.
\begin{itemize}
\item[(a)] For $\mathbf a=(a_0,\ldots,a_n)\in\prod_{i=0}^n A_i$ include
the distinguished point $x_v(\mathbf a)$ whose first $n+1$ coordinates are $a_0,\ldots,a_n$.
\item[(b)] For $n\ge1$ we also allow a graph vector in the penultimate coordinate. Let $c$ be the incoming colour at $v$. For $a_i\in A_i$ ($0\le i\le n-2$), $a\in A_n$ and
$b\in\C_{n-1}$ include the points
\begin{equation*}
 (a_0,\ldots,a_{n-2},g_{(c,a),b}(\xi),a)
\end{equation*}
as $\xi$ ranges over the vertices of the level $n-1$ graph
of type $(c,a)$. The initial list is empty for $n=1$.
\end{itemize}
Equip this set with the metric
\begin{equation}\label{metric}
 d(x,y)=\max\left\{\rho(\tau(x),\tau(y)),\sup_{i\ge0}\|q_i(x)-q_i(y)\|\right\}.
\end{equation}
Use the same $a_*\in A_0$ at the root as base point for all trees. A rooted subtree inherits the metric and the base point.

\begin{remark}\label{link}
If $\tau(x)$ has depth less than $n$, then $q_n(x)=0$.
If $q_n(x)=g_{(c,a),b}(\xi)$, then $\tau(x)$ has depth $n+1$,
the edge entering $\tau(x)$ has colour $c$, and $q_{n+1}(x)=a$.
With the node, the earlier coordinates, the shift $b$ and the
type $(c,a)$ fixed, varying $\xi$ gives a graph in which each
edge has length $\sqrt{2}\,s_n$. By \eqref{near}, replacing
$q_n(x)$ by $a_n(z_b(\xi))$ yields a distinguished point at
distance at most $5L_n$ from $x$.
\end{remark}

To represent operators by signed measures, we need uniformly separated truncations. At level $n$ we retain one further level so that the colour and label in Remark~\ref{link} remain visible.
\begin{lemma}\label{truncate}
The space $M_p(T)$ is complete and discrete, has diameter at most one and cardinality at most $\max\{\aleph_0,|T|\}$. For every $n\ge0$ there is a contraction $P_n$ onto an $s_{n+1}$-separated space $S_n$ retaining the node and coordinates through depth $n+1$.
\end{lemma}
\begin{proof}
For all $x,y$, we have
\begin{equation*}
 \rho(\tau(x),\tau(y))\le r_1,\quad
 \|q_i(x)-q_i(y)\|\le10K_i\le10/16.
\end{equation*}
Each node $v$ of depth $m$ is at distance at least $r_{m+1}$ from every other node. Its fibre is finite, which gives discreteness and the cardinal bound.

Let $(x_l)$ be Cauchy. For each $j\ge1$ choose $N_j$ such that
\begin{equation*}
 \rho(\tau(x_l),\tau(x_k))<r_j\quad(l,k\ge N_j).
\end{equation*}
Thus the nodes in this tail agree through depth $j$. If one has depth less than $j$, all are equal and the Cauchy sequence is eventually constant in a finite fibre. If this never happens, the common initial segments for successive $j$ agree on their overlaps and form an infinite branch, a contradiction.

Write $v|_k$ for the ancestor at depth $\min\{k,\operatorname{depth}(v)\}$. Equip the image $S_n$ of the following map with the maximum metric of \eqref{metric}.
\begin{equation*}
 P_n x=(\tau(x)|_{n+1},q_0(x),\ldots,q_{n+1}(x)).
\end{equation*}
The elements of $S_n$ are truncated data. A point at depth $n+2$ may have a graph vector in coordinate $n+1$, so its truncation need not belong to $M_p(T)$ at the truncated node.

Truncation cannot decrease the first depth of disagreement, so $d(P_nx,P_ny)\le d(x,y)$. Distinct truncated nodes are at least $r_{n+1}\ge s_{n+1}$ apart. Distinct values in coordinate $i\le n+1$ are at least $s_i\ge s_{n+1}$ apart by Lemma~\ref{short}. The image may be infinite.
\end{proof}

\section{Operators between free spaces over trees}\label{sec:operators}
Theorem~\ref{root-estimate} compares ordinal ranks using a finite tuple of root evaluations. Under \eqref{fix} the average in \eqref{average} starts above $3/4$. As we follow a source edge at depth $n$, we retain finitely many target successors of the same colour at a loss of at most $3\eps_n$. The total loss is less than $3/4$, so the family stays nonempty. Finiteness lets us take its largest rank even when the source rank is a limit ordinal.

\subsection*{Signed measures and test functions}
Let $T_1,T_2$ be any two coloured trees as in Section~\ref{sec:trees}, with base points $o,o'$ in $M_p(T_1),M_p(T_2)$, respectively. Suppose
\begin{equation*}
 T:\F(M_p(T_1))\longrightarrow\F(M_p(T_2)),\quad \|T\|\le p.
\end{equation*}
For a real Lipschitz function $f$ on the target put
\begin{equation*}
 \Lambda_x(f):=f(o')+\langle f-f(o'),T\delta_x\rangle
 \quad(x\in M_p(T_1)).
\end{equation*}
Then $\Lambda_x(1)=1$. Since
\begin{equation*}
 \Lambda_x(f)-\Lambda_y(f)
 =\langle f-f(o'),T(\delta_x-\delta_y)\rangle,\quad
 \|\delta_x-\delta_y\|=d(x,y),
\end{equation*}
we have
\begin{equation}\label{lip}
 |\Lambda_x(f)-\Lambda_y(f)|\le p\,d(x,y)\Lip(f).
\end{equation}

Fix a depth $n$ and let $P_n$ be the target truncation of Lemma~\ref{truncate}. We shall use only functions of the truncated data. Every bounded function $f$ on $S_n$ satisfies $\Lip(f)\le2\|f\|_\infty/s_{n+1}$ by separation. We identify $f$ with its pullback under $P_n$.

For each $x$ we claim that there is a signed measure $\mu_x$ on $S_n$, depending on $n$, such that
\begin{equation}\label{mass}
 \Lambda_x(f\circ P_n)=\int_{S_n} f\,d\mu_x,\quad
 \mu_x(S_n)=1,\quad \|\mu_x\|_{\mathrm{TV}}\le V_n.
\end{equation}
To see this, put $t_*=P_n(o')$. As $\delta_{t_*}=0$, we can adjust the coefficient at $t_*$ in any finite linear combination of evaluations to make the sum of the coefficients zero. For such a family $(c_t)$ set
\begin{equation*}
 \varphi(t)=\frac{s_{n+1}}2(\operatorname{sgn}c_t-\operatorname{sgn}c_{t_*}).
\end{equation*}
Then $\varphi(t_*)=0$ and $\Lip(\varphi)\le1$ by separation. Since $\sum_t c_t=0$,
\begin{equation*}
 \frac{s_{n+1}}2\sum_t|c_t|
 =\Big\langle\varphi,\sum_t c_t\delta_t\Big\rangle
 \le\Big\|\sum_t c_t\delta_t\Big\|.
\end{equation*}
Let $\xi=\widehat P_nT\delta_x\in\F(S_n)$. Since $P_n$ is contractive and $d(x,o)\le1$, we have $\|\xi\|\le p$. Choose finitely supported families $c^{(j)}$ of sum zero such that $\xi_j=\sum_t c_t^{(j)}\delta_t\to\xi$. The preceding estimate gives
\begin{equation*}
 \|c^{(j)}-c^{(l)}\|_1\le\frac{2}{s_{n+1}}\|\xi_j-\xi_l\|.
\end{equation*}
Thus $c^{(j)}\to c$ in $\ell_1(S_n)$, with $\sum_t c_t=0$ and $\|c\|_1\le2p/s_{n+1}$. For every $f$ on $S_n$ with $\|f\|_\infty<\infty$,
\begin{equation*}
 \langle f-f(t_*),\xi\rangle
 =\lim_j\sum_t c_t^{(j)} f(t)=\sum_t c_t f(t).
\end{equation*}
For every $E\subseteq S_n$ put
\begin{equation*}
 \mu_x(E)=\1_E(t_*)+\sum_{t\in E}c_t.
\end{equation*}
The family $c\in\ell_1(S_n)$ has at most countable support, since each set $\{t:|c_t|\ge1/m\}$ is finite. Absolute convergence now gives countable additivity and \eqref{mass}, with $\|\mu_x\|_{\mathrm{TV}}\le1+2p/s_{n+1}=V_n$. In particular, for every $\eta>0$ there is a finite set $S\subseteq S_n$ containing $t_*$ such that
\begin{equation*}
 |\mu_x|(S_n\setminus S)=\sum_{t\notin S}|c_t|<\eta.
\end{equation*}

We next construct the functions to be averaged. One factor tests the label at a given depth. For $a\in A_i$ put
\begin{equation*}
 b_{i,a}(y):=\left(1-\frac{\|\pi_i q_i(y)-a\|}{K_i}\right)_+.
\end{equation*}
This $[0,1]$-valued function is $1/K_i$-Lipschitz and vanishes before depth $i$, since $\|a\|=4K_i$. For a family $B$ of depth $n$ nodes in $T_2$, let $\Cone(B)$ consist of the points whose nodes equal or descend from a member of $B$. For $u\in\prod_{i=0}^n A_i$ put
\begin{equation*}
 H_{B,u}:=\1_{\Cone(B)}\prod_{i=0}^n b_{i,u_i}.
\end{equation*}
The indicator depends only on the node through depth $n$ and has Lipschitz constant at most $1/r_n$. For factors with values in $[0,1]$ we have
\begin{equation*}
 \left|\prod_{i=0}^n a_i-\prod_{i=0}^n a'_i\right|
 \le\sum_{i=0}^n |a_i-a'_i|,\quad
 \sum_{i=0}^n K_i^{-1}\le K_n^{-1}\sum_{j=0}^n100^{-j}.
\end{equation*}
Hence $H_{B,u}$ factors through $P_n$ and on both spaces satisfies
\begin{equation}\label{test}
 \Lip(H_{B,u})\le\frac1{r_n}+\sum_{i=0}^n\frac1{K_i}\le\frac3{K_n}.
\end{equation}
For a source node $v$ of depth $n$ set
\begin{equation}\label{average}
 D(v,B):=\E_u\Lambda_{x_v(u)}(H_{B,u}),
\end{equation}
where $u$ has distribution $\nu_0\otimes\cdots\otimes\nu_n$. To pass from $v$ to a child, we must test both the colour of the new edge and the label at its endpoint.

For $c\in\{0,1\}$ let $C_{n,c}$ be the indicator of target points whose nodes have depth at least $n+1$ and whose edge entering that depth has colour $c$. It factors through $P_n$ and is $1/r_{n+1}$-Lipschitz, since different values force divergence by depth $n+1$. For $a\in A_{n+1}$ put
\begin{equation*}
 \varphi_{n,c,a}=C_{n,c} b_{n+1,a}.
\end{equation*}
The function $\varphi_{n,c,a}$ selects the colour $c$ and measures how close the next projected coordinate is to $a$. The term involving $1-\varphi_{n,c,a}$ will be subtracted in Lemma~\ref{pass}. We therefore need only an upper bound for its average, which may have either sign.
\begin{lemma}\label{cost}
Let $w$ be a child of $v$, let $c$ be the colour of $vw$ and let $B$ be any family of target nodes at depth $n$. For every $a\in A_{n+1}$,
\begin{equation}\label{insert}
 \E_u\Lambda_{x_w(u,a)}\big(H_{B,u}(1-\varphi_{n,c,a})\big)\le\eps_n.
\end{equation}
\end{lemma}
\begin{proof}
Following the signed edge argument of \cite[Sections~3--6]{O}, we test the two orientations of an edge with opposite signs. For this to work, we must discard a set of target states at each endpoint. Longest matching walks will tell us which states to discard and why their average cost is small.

Fix $u_0,\ldots,u_{n-1}$, an empty list for $n=0$, and abbreviate $s_n,L_n,K_n,\Delta_n$ by $s,L,K,\Delta$. For a shift $b\in\C_n$ consider the graph of type $(c,a)$ at $w$ with these earlier coordinates. Write $X_x$ for the source point corresponding to a vertex $x$ and put
\begin{equation*}
 u(x)=(u_0,\ldots,u_{n-1},a_n(z_b(x))),\quad
 F_x=H_{B,u(x)}(1-\varphi_{n,c,a}).
\end{equation*}
Both factors of $F_x$ take values in $[0,1]$. By \eqref{test},
\begin{equation*}
 \Lip(F_x)\le\frac3{K_n}+\frac1{r_{n+1}}+\frac1{K_{n+1}}\le\frac4{K_{n+1}}.
\end{equation*}
Here we used $r_{n+1}=16K_{n+1}$ and $K_{n+1}\le K_n/100$. Since $4L/K_{n+1}=\eps_n/(25p)$, $LF_x$ is $1$-Lipschitz. If $q_n(t)$ has type $(c,a)$, then $C_{n,c}(t)=1$ and $q_{n+1}(t)=a$ by Remark~\ref{link}, so $F_x(t)=0$.

Call $(x,t)$ compatible if $q_n(t)$ has no type or a type different from $(c,a)$, and
\begin{equation*}
 \|\lambda_n(z_b(x))-\pi_n q_n(t)\|\le2K.
\end{equation*}
Let $x,y$ be adjacent vertices and let $t,t'\in S_n$ satisfy
$d(t,t')<2L$. We claim that if $F_x(t)>0$ or $F_y(t')>0$,
then both $(x,t)$ and $(y,t')$ are compatible.
By symmetry, assume that $F_x(t)>0$. Then $q_n(t)$ cannot
have type $(c,a)$, by the vanishing property above. Since
\begin{equation*}
 \|q_n(t)-q_n(t')\|\le d(t,t')<2L,
\end{equation*}
Lemma~\ref{short} applied to the two-point sequence
$(q_n(t),q_n(t'))$ shows that $q_n(t')$ cannot have this
type either. Moreover, $F_x(t)>0$ implies
$\|\pi_n q_n(t)-a_n(z_b(x))\|<K$. Hence
\begin{align*}
 \|\lambda_n(z_b(x))-\pi_n q_n(t)\|&\le 2L+K<2K,\\
 \|\lambda_n(z_b(y))-\pi_n q_n(t')\|
 &\le s+2L+K+d(t,t')<2K.
\end{align*}
This proves the claim.

Consider a nonbacktracking walk $x_0,\ldots,x_m$ and states $t_0,\ldots,t_m\in S_n$ such that each pair $(x_i,t_i)$ is compatible and $d(t_i,t_{i+1})<2L$. Applying Lemma~\ref{incompatible} to coordinate $n$ gives a uniform upper bound for $m$. For each compatible pair $(x,t)$ let $h(x,t)$ be the largest such $m$ starting at $(x,t)$, allowing $m=0$.

For an oriented edge $xy$, let $E_{xy}$ consist of the states $t$ for which $(x,t)$ is compatible, $h(x,t)>0$ and every longest walk from $(x,t)$ starts with $xy$. For each state $t$ at most one first edge is forced. Thus for fixed $x$ the sets $E_{xy}$ are pairwise disjoint, and \eqref{mass} gives
\begin{equation}\label{exception}
 \sum_{y\sim x}|\mu_{X_x}|(E_{xy})\le V_n.
\end{equation}

We now construct the test function for an edge $xy$. First observe that
\begin{equation*}
 t\notin E_{xy},\quad t'\notin E_{yx},\quad d(t,t')<2L
 \quad\Rightarrow\quad F_x(t)=F_y(t')=0.
\end{equation*}
Otherwise both pairs are compatible. Since $t\notin E_{xy}$, we may take a longest walk from $(x,t)$ that either has length zero or starts with an edge other than $xy$. Prepending $(y,t')$ gives a nonbacktracking walk, so $h(y,t')\ge h(x,t)+1$. Interchanging the pairs gives the opposite strict inequality.

We may therefore prescribe
\begin{equation*}
 f(t)=LF_x(t)\quad(t\notin E_{xy}),\quad
 f(t')=-LF_y(t')\quad(t'\notin E_{yx}).
\end{equation*}
These prescriptions agree on the overlap. Within each domain the Lipschitz constant is at most one. For a pair from different domains the values either both vanish or differ by at most $2L$ at distance at least $2L$. Write $f_0$ for the resulting function on $D_0=(S_n\setminus E_{xy})\cup(S_n\setminus E_{yx})$. If $D_0\ne\varnothing$, use McShane's extension theorem~\cite{Mc} and truncate to $[-L,L]$ by setting
\begin{equation*}
 f_1(t)=\inf_{u\in D_0}\big(f_0(u)+d(t,u)\big),\quad
 f(t)=\max\{-L,\min\{L,f_1(t)\}\}.
\end{equation*}
If $D_0=\varnothing$, take $f=0$. In either case $f$ is $1$-Lipschitz and agrees with both prescriptions. The errors $LF_x-f$ and $LF_y+f$ vanish outside $E_{xy}$ and $E_{yx}$, respectively, and have absolute value at most $2L$. By linearity,
\begin{align*}
 L\big(\Lambda_{X_x}(F_x)+\Lambda_{X_y}(F_y)\big)
 &= \Lambda_{X_x}(f)-\Lambda_{X_y}(f)\\
 &\quad+\int (LF_x-f)\,d\mu_{X_x}
       +\int (LF_y+f)\,d\mu_{X_y}.
\end{align*}
Since $d(X_x,X_y)=\sqrt2\,s$, \eqref{lip} and
\eqref{mass} yield
\begin{equation*}
 L\big(\Lambda_{X_x}(F_x)+\Lambda_{X_y}(F_y)\big)
 \le 2ps+2L\big(|\mu_{X_x}|(E_{xy})+|\mu_{X_y}|(E_{yx})\big).
\end{equation*}

We first average over the edges, keeping the shift fixed. For a uniformly chosen oriented edge $(x,y)$, each endpoint is uniform on the vertex set $U$ by regularity. Hence \eqref{exception} gives
\begin{equation*}
 \E_{(x,y)}|\mu_{X_x}|(E_{xy})
 =\frac1{|U|\Delta}\sum_{x\in U}\sum_{y\sim x}|\mu_{X_x}|(E_{xy})
 \le\frac{V_n}{\Delta}.
\end{equation*}
Reversal preserves the distribution of the edge. Averaging the preceding edge inequality and dividing by $2L$, we obtain
\begin{equation*}
 \E_x\Lambda_{X_x}(F_x)\le\frac{ps}{L}+\frac{2V_n}{\Delta}
 \le\frac{\eps_n}{5}.
\end{equation*}
By Remark~\ref{link}, $d(X_x,x_w(u(x),a))\le5L$. Hence \eqref{lip} implies
\begin{equation*}
 \big|\Lambda_{x_w(u(x),a)}(F_x)-\Lambda_{X_x}(F_x)\big|
 \le 5pL\frac4{K_{n+1}}=\frac{\eps_n}{5}.
\end{equation*}
For fixed $x$, the map $b\mapsto z_b(x)$ is a translation of $\C_n$. Hence $a_n(z_b(x))$ has distribution $\nu_n$ for uniform $b$. Once $X_x$ has been replaced by $x_w(u(x),a)$, both this point and the test function depend on $x,b$ only through $a_n(z_b(x))$. Combining the preceding estimates and averaging over $b,x$ and the earlier labels, we obtain
\begin{equation*}
 \E_u\Lambda_{x_w(u,a)}\big(H_{B,u}(1-\varphi_{n,c,a})\big)
 =\E_{u_0,\ldots,u_{n-1},b,x}
     \Lambda_{x_w(u(x),a)}(F_x)
 \le\frac{2\eps_n}{5}.
\end{equation*}
This proves \eqref{insert}.
\end{proof}

We now compare the averages in \eqref{average} at two consecutive levels. We first take all target children of the required colour and then retain a finite subset. We control the error in this last step by the total variation of the measures.
\begin{lemma}\label{pass}
Under the assumptions of Lemma~\ref{cost} there is a finite set $B'$ of children of members of $B$, all with incoming colour $c$, such that
\begin{equation}\label{next}
 D(w,B')\ge D(v,B)-3\eps_n.
\end{equation}
\end{lemma}
\begin{proof}
Let $B^+$ consist of all children reached from $B$ by edges of colour $c$. By definition,
\begin{equation*}
 H_{B^+,(u,a)}=H_{B,u}\,\varphi_{n,c,a}.
\end{equation*}
Since $\|a\|=4K_{n+1}$, \eqref{metric} gives $d(x_v(u),x_w(u,a))=r_{n+1}$. Hence \eqref{lip}, \eqref{test} and \eqref{radii} give
\begin{equation*}
 \left|\Lambda_{x_w(u,a)}(H_{B,u})-\Lambda_{x_v(u)}(H_{B,u})\right|
 \le\frac{3pr_{n+1}}{K_n}\le\frac{3\eps_n}{100}.
\end{equation*}
Taking $a$ with law $\nu_{n+1}$ independently of $u$ and applying Lemma~\ref{cost} for each $a$, we obtain
\begin{align*}
 D(w,B^+)
 &= \E_{u,a}\Lambda_{x_w(u,a)}(H_{B,u})
 \\ &\quad-\E_{u,a}\Lambda_{x_w(u,a)}\big(H_{B,u}(1-\varphi_{n,c,a})\big)\\
 &\ge D(v,B)-3pr_{n+1}/K_n-\eps_n
 \ge D(v,B)-2\eps_n.
\end{align*}

The operator $T$ may have infinite rank. We make a separate finite selection at each level, working entirely on $S_n$. Both $H_{B,u}$ and $H_{B^+,(u,a)}$ factor through $P_n$, which retains the node and coordinates through depth $n+1$. Thus we never have to compare measures from different truncations. Since only finitely many $x_w(u,a)$ occur, we may take the union of the corresponding finite sets to obtain $S\subseteq S_n$ with
\begin{equation*}
 \max_{u,a}|\mu_{x_w(u,a)}|(S_n\setminus S)<\eps_n.
\end{equation*}
Write $\tau_n(t)$ for the truncated node of $t\in S_n$ and put
\begin{equation*}
 B':=B^+\cap\{\tau_n(t):t\in S\}.
\end{equation*}
The cone indicators agree on $S$ and the other factors take values in $[0,1]$. Hence
\begin{equation*}
 |D(w,B^+)-D(w,B')|\le\max_{u,a}|\mu_{x_w(u,a)}|(S_n\setminus S)<\eps_n.
\end{equation*}
Combining the two estimates proves \eqref{next}.
\end{proof}

\subsection*{Testing a sequence of ordinals}
We now arrange for the same root evaluations to test countably many ranks. Given $\mathbf c=(c_n)_{n\ge0}$, form $T(\mathbf c)$ by attaching a separate path for each $n$ to a common root. The path for $n$ has $n$ edges of colour zero followed by one of colour one. We denote this word by $0^n1$. The paths share only the root, even when their first edges have the same colour. Identify the endpoint of the path for $n$ with the root of $\T_{c_n}$. Every branch chooses a single path at the first step, so the tree has no infinite branch.

Write $T[n,\gamma]$ for the tree with just the path $0^n1$ and the attached tree $\T_\gamma$. Put
\begin{equation*}
 \mathcal E_p(\mathbf c)=\F(M_p(T(\mathbf c))),\quad
 \mathcal E_p[n,\gamma]=\F(M_p(T[n,\gamma])).
\end{equation*}
In all these spaces we write $e_a$ for the evaluation at the root point with label $a\in A_0$, suppressing the ambient tree. For $\gamma\le c_n$, sending the root of $\T_\gamma$ to the root of $\T_{c_n}$ and retaining subsequent ranks gives a rooted, colour-preserving subtree. Hence $\mathcal E_p[n,\gamma]$ embeds isometrically into $\mathcal E_p(\mathbf c)$ with $e_a$ fixed.

We show that an operator of norm at most $p$ can no longer approximately preserve the root evaluations when the source rank exceeds the target rank.
\begin{theorem}\label{root-estimate}
Put $\delta=K_0/32$. Write $e_a$ and $e_a^\prime$ for the source and target root evaluations, respectively. If $\gamma>c_n$, there is no operator
$T_0:\mathcal E_p[n,\gamma]\to \mathcal E_p(\mathbf c)$ satisfying
\begin{equation}\label{fix}
 \|T_0\|\le p,\quad \max_{a\in A_0}\|T_0e_a-e'_a\|\le\delta .
\end{equation}
If $\alpha>\beta$, no operator from $\F(M_{p,\alpha})$ to $\F(M_{p,\beta})$ satisfies \eqref{fix} for the corresponding root evaluations.
\end{theorem}
\begin{proof}
Suppose that $T_0$ satisfies \eqref{fix} and take $T=T_0$ in the preceding estimates. Denote the source and target roots by $v_0,v'_0$ and put $B_0=\{v'_0\}$. For $a\in A_0$ put $H_a=H_{B_0,(a)}$. Since $H_a(x_{v'_0}(a))=1$, we have
\begin{align*}
 \Lambda_{x_{v_0}(a)}(H_a)-1
 &= \langle H_a-H_a(o'),T_0e_a-e'_a\rangle,\\
 \left|\Lambda_{x_{v_0}(a)}(H_a)-1\right|
 &\le (3/K_0)\delta.
\end{align*}
Averaging with respect to $\nu_0$ gives $D(v_0,B_0)\ge1-3\delta/K_0>3/4$.
By Lemma~\ref{pass}, after any chosen source edge at depth $j$ there is a finite family $B_{j+1}$ of target children of the same colour with
\begin{equation*}
 D(v_{j+1},B_{j+1})\ge \frac34-3\sum_{l=0}^j\eps_l>0,
\end{equation*}
since $\sum_l\eps_l=1/128$. In particular, $B_{j+1}\ne\varnothing$, since $H_{\varnothing,u}=0$ for all $u$.
For the first assertion follow the path $0^n1$. Only the target path indexed by $n$ has its first edge of colour one in position $n+1$. Hence $B_{n+1}$ consists of the root of $\T_{c_n}$, whose rank is less than $\gamma$. In the second assertion the strict inequality already holds at the roots.

At any such depth $j$ we have
\begin{equation*}
 \beta_j:=\max_{t\in B_j}\rk(t)<\rk(v_j).
\end{equation*}
The maximum exists by finiteness and nonemptiness. Choose the child $v_{j+1}$ of rank $\beta_j$ and apply Lemma~\ref{pass} to this edge. Each $t'\in B_{j+1}$ has a parent $t\in B_j$, whence
\begin{equation*}
 \rk(t')<\rk(t)\le\beta_j=\rk(v_{j+1}).
\end{equation*}
Thus the strict inequality persists. If $\beta_j=0$, this already contradicts nonemptiness of $B_{j+1}$. Otherwise iteration would yield an infinite strictly decreasing sequence of ordinals.
\end{proof}

The rank comparison also works when the root evaluations are known only approximately in a space through which the identity factors. Put $\rho_p=\delta/(3p)$. For a Banach space $Z$ and a tuple $y=(y_a)_{a\in A_0}$ in $Z$, we say that the test for $(p,n,\gamma)$ succeeds at $(Z,y)$ if there is a linear operator
\begin{equation}\label{success}
 V:\mathcal E_p[n,\gamma]\to Z,\quad
 \|V\|\le1,\quad \max_a\|Ve_a-y_a\|<\rho_p .
\end{equation}
If $P:Z\to Z'$ is a linear contraction, a successful test remains successful at $(Z',Py)$, by composition.

The point of the next lemma is that a single approximation $y$ works for every $n$.
\begin{lemma}\label{recognize}
Suppose $J:\mathcal E_p(\mathbf c)\to Z$ and $L:Z\to \mathcal E_p(\mathbf c)$ satisfy
\begin{equation*}
 LJ=\Id,\quad \|J\|\le1,\quad\|L\|\le p,\quad
 \max_a\|Je_a-y_a\|<\rho_p .
\end{equation*}
For every $n$, the test \eqref{success} succeeds exactly for $\gamma\le c_n$.
\end{lemma}
\begin{proof}
If $\gamma\le c_n$, restrict $J$ to the isometric copy of $\mathcal E_p[n,\gamma]$ given by the rooted subtree. Conversely, if \eqref{success} holds, then $\|LV\|\le p$ and
\begin{equation*}
 \max_a\|LVe_a-e_a\|\le p\max_a\|Ve_a-Je_a\|<2p\rho_p<\delta.
\end{equation*}
By Theorem~\ref{root-estimate} we must have $\gamma\le c_n$.
\end{proof}

\section{Embeddings and star-shaped open sets}\label{sec:open}
We first embed the tree metrics into $X$ with distortion bounded independently of the tree and of $p$. We then use these embeddings to construct the open sets in Theorem~\ref{many}. For Theorem~\ref{count} we will use the same embeddings at a sequence of scales tending to zero.

\subsection*{Embedding the tree metrics}
The two terms in~\eqref{metric} suggest how to embed $M_p(T)$. We put the coordinates in a separable subspace of $X$ and distinguish the nodes in the quotient.

\begin{lemma}\label{embed}
	Let $X$ be an infinite-dimensional Banach space of density
	$\kappa$. For every $p\in\mathbb{N}$ and every tree $T$ as
	defined in Section~\ref{sec:trees} with $|T|\leq\kappa$, there exists
	a bi-Lipschitz embedding $f:M_p(T)\to X$ such that
	\begin{equation*}
	d_{M_p(T)}(u,v)
	\leq \|f(u)-f(v)\|
	\leq 1024\,d_{M_p(T)}(u,v)
	\end{equation*}
	for all $u,v\in M_p(T)$.
\end{lemma}

\begin{proof}
	Fix $p\geq 1$ and a tree $T$ as in the statement. We first construct a separable closed subspace
	$Y$ of $X$ such that $X/Y$ is infinite-dimensional and
	$\dens(X/Y)=\kappa$.
	
	We construct finite-dimensional subspaces $(Z_m)_{m\ge1}$
	of $X$, one at a time. For each $i\ge0$, we take
	$Z_{2i+1}=U_iE_i$, where $U_i:E_i\to X$ is linear and
	\begin{equation*}
	 \frac12\|z\|\le \|U_i z\|\le \|z\|\qquad(z\in E_i),
	\end{equation*}
	and we take $Z_{2i+2}$ to be one-dimensional.

	After choosing $Z_m$, put $F_m=Z_1+\cdots+Z_m$.
	By compactness of the unit sphere of $F_m$ and the Hahn--Banach
	theorem, choose a finite set $D_m\subseteq S_{X^*}$ such that
	\begin{equation*}
	 \|z\|\le 2\max_{f\in D_m}|f(z)|\qquad(z\in F_m).
	\end{equation*}
	We choose $Z_{m+1}$ in the common kernel of all functionals
	in $D_1\cup\cdots\cup D_m$. The common kernel has finite
	codimension in $X$ and is therefore infinite-dimensional.
	Thus Dvoretzky's theorem~\cite{D} gives the required maps
	$U_i$ at the odd stages (starting with $X$ itself), and at each even stage we may
	choose any one-dimensional subspace of the common kernel.

	For $z\in F_m$ and $w$ in the span of the subsequent subspaces,
	\begin{equation*}
	 \|z\|\le 2\max_{f\in D_m}|f(z)|
	       = 2\max_{f\in D_m}|f(z+w)|\le 2\|z+w\|.
	\end{equation*}
	Hence the sum is direct, and the initial segment projections
	$P_m(z+w)=z$ extend to the closed linear span of all the $Z_m$
	with $\|P_m\|\le 2$. Set $P_0=0$. For every $m\ge1$, the
	coordinate projection onto $Z_m$ satisfies
	\begin{equation*}
	 \|P_m-P_{m-1}\|\le \|P_m\|+\|P_{m-1}\|\le 4.
	\end{equation*}

	Let $Y$ be the closed linear span of the subspaces $U_iE_i$.
	Each projection $P_{2i+2}-P_{2i+1}$ vanishes on $Y$.
	Thus, choosing one nonzero vector from each $Z_{2i+2}$,
	we obtain a family of linearly independent cosets in $X/Y$.
	It follows that $X/Y$ is infinite-dimensional. Moreover,
	$\dens(X/Y)=\kappa$, since the sum of a countable dense
	subset of $Y$ and a set of representatives of a dense
	subset of $X/Y$ is dense in $X$.
	
	For $x,y\in M_p(T)$, define
	\begin{equation*}
	F(x)=\sum_i U_iq_i(x),
	\qquad
	d_E(x,y)=\sup_i\|q_i(x)-q_i(y)\|.
	\end{equation*}
	Note that the sum defining $F(x)$ is finite for each $x$.
	We claim that
	\begin{equation}\label{coord}
		\frac{d_E(x,y)}{8}
		\leq \|F(x)-F(y)\|
		\leq 3d_E(x,y).
	\end{equation}
	
	Indeed, applying the projection $P_{2i+1}-P_{2i}$ onto
	$U_iE_i$ to $F(x)-F(y)$, we obtain
	\begin{equation*}
	\frac{1}{2}\|q_i(x)-q_i(y)\|
	\leq \|U_i(q_i(x)-q_i(y))\|
	\leq 4\|F(x)-F(y)\|.
	\end{equation*}
	Taking the supremum over $i$ yields the lower estimate
	in \eqref{coord}.
	
	To establish the upper estimate, let $j$ be the first
	coordinate at which $x$ and $y$ differ. By Lemma~\ref{short},
	we have $d_E(x,y)\geq s_j$. Each of the terms corresponding
	to $j$ and $j+1$ has norm at most $d_E(x,y)$, whereas,
	by \eqref{tail}, the remaining terms contribute at most
	\begin{equation*}
	\sum_{i\geq j+2}10K_i
	\leq \frac{10}{16}\frac{100}{99}r_{j+2}
	\leq s_j.
	\end{equation*}
	This establishes the upper estimate in \eqref{coord}.
	If all coordinates coincide, both sides vanish.
	
	Let $Q:X\to X/Y$ be the canonical quotient map.
	For each nonroot node $v$ of $T$, choose a vector $e_v\in X$
	such that
	\begin{equation*}
	\|e_v\|\leq 2,\qquad
	\|Qe_v\|=1,\qquad
	\|Qe_v-Qe_w\|\geq \frac{1}{2}
	\quad (v\neq w).
	\end{equation*}
	Such a family can be constructed by transfinite induction
	after enumerating the nonroot nodes by an initial ordinal
	not exceeding $\kappa$. At each stage $\xi$, the closed
	linear span of the previously chosen images is a proper
	subspace of $X/Y$. Indeed, if $\xi$ is finite, this span
	is finite-dimensional. If $\xi$ is infinite, the rational
	linear span is dense in the corresponding closed linear
	span and has cardinality at most $|\xi|<\kappa$.
	Applying Riesz's lemma in $X/Y$ and lifting the resulting
	unit vector yields the desired family.
	
	For each node $v$, let $v|_i$ denote its ancestor at depth
	$i$, and define
	\begin{equation*}
	G(v)=\sum_{i=1}^{\operatorname{depth}(v)}r_i e_{v|_i}.
	\end{equation*}
	Suppose that the paths corresponding to $v$ and $w$ first
	differ at depth $j$. The term of index $j$ in $G(v)-G(w)$
	has norm at most $4r_j$, and its image under $Q$ has norm
	at least $r_j/2$. The same estimates hold if one of the
	paths terminates at depth $j-1$. Furthermore, the norm
	of the remaining terms is bounded above by
	\begin{equation*}
	4\sum_{i>j}r_i\leq \frac{4r_j}{99}.
	\end{equation*}
	Since $\rho(v,w)=r_j$, it follows that
	\begin{equation}\label{node}
		\frac{1}{3}\rho(v,w)
		\leq \|Q(G(v)-G(w))\|,
		\qquad
		\|G(v)-G(w)\|\leq 5\rho(v,w).
	\end{equation}
	
	Finally, define
	\begin{equation*}
	U(x):=F(x)+G(\tau(x)),
	\qquad
	d':=\|U(x)-U(y)\|.
	\end{equation*}
	Since $QF=0$, inequality \eqref{node} yields
	\begin{equation*}
	\rho(\tau(x),\tau(y))\leq 3d'.
	\end{equation*}
	Combining \eqref{coord} and \eqref{node}, we obtain
	\begin{equation*}
	\begin{aligned}
		d_E(x,y)
		&\leq 8\bigl(d'+5\rho(\tau(x),\tau(y))\bigr)\\
		&\leq 128d'.
	\end{aligned}
	\end{equation*}
	These estimates, together with \eqref{metric}, imply that
	\begin{equation*}
	\frac{d(x,y)}{128}
	\leq d'
	\leq 3d_E(x,y)+5\rho(\tau(x),\tau(y))
	\leq 8d(x,y).
	\end{equation*}
	Hence $U$ is a bi-Lipschitz embedding with distortion
	at most $128\cdot 8=1024$.
	
	Setting $f=128U$, we obtain
	\begin{equation*}
	d(x,y)\leq \|f(x)-f(y)\|\leq 1024d(x,y),
	\end{equation*}
	as required.
\end{proof}

\subsection*{A common set and the model spaces}
For nonempty indices in Theorem~\ref{many}, the closures of the open sets will share a common subset $A$. A Lipschitz retraction onto $A$ gives a bounded linear extension operator continuous for pointwise convergence, so we can split off $\F(A)$ as in \cite[Lemma~2.2]{K}. We identify the remaining summands using separation outside $A$ (cf.~\cite[Proposition~2]{HN}).

Fix $X,\kappa$ and $\eta$ as in Theorem~\ref{many}, and put $\lambda:=\kappa^+$. Choose $u\in S_X$ and $f\in S_{X^*}$ with $f(u)=1$. Then $Y:=\ker f$ is an infinite-dimensional hyperplane of density $\kappa$. Choose $s>1$ and $\theta>0$ with $s(1+2\theta)<1+\eta$. Put
\begin{equation*}
 U:=B_X^\circ\cup
 \{t(u+\theta v):0<t<1,\ v\in 2B_Y^\circ\},
 \quad A:=\overline{U}.
\end{equation*}
In particular, $f\le1$ on $A$. For $f(x)>0$ we use the coordinates
\begin{equation*}
 t:=f(x),\quad v(x):=\frac{1}{\theta}\left(\frac{x}{f(x)}-u\right)\in Y,
 \quad x=t(u+\theta v(x)).
\end{equation*}

For $\mathbf c\in\lambda^\omega$ and a positive integer $p$, let
\begin{equation*}
 N_p(\mathbf c):=M_p(T(\mathbf c)),\qquad
 \mathcal E_p(\mathbf c)=\F(N_p(\mathbf c)).
\end{equation*}
Thus $N_p(\mathbf c)$ carries the tree metric, and the root evaluations in $\mathcal E_p(\mathbf c)$ provide the tuple with which we test the ranks $c_n$. Each attached tree $\T_{c_n}$ has at most $\kappa$ nodes, since its nodes are finite sequences in $c_n+1$ and $|c_n+1|\le\kappa$. Thus $T(\mathbf c)$ has at most $\kappa$ nodes. By Lemma~\ref{truncate}, $N_p(\mathbf c)$ is complete and discrete, with diameter at most one and cardinality at most $\kappa$. For a point $x$ at depth $m$ put
\begin{equation*}
 b_{p,m}:=2^{-18}\min\{r_{m+1},s_m\},\quad b(x):=b_{p,m},
\end{equation*}
where $r_{m+1}$ and $s_m$ are the scales corresponding to $p$. By~\eqref{metric} and Lemma~\ref{short},
\begin{equation}\label{ball-size}
 2^{18}b(x)\le d(x,x')\quad(x'\ne x).
\end{equation}
Indeed, a point at a different node is at distance at least $r_{m+1}$ from $x$, whereas distinct points at the same node differ by at least $s_m$ in some coordinate.

To model the closed ray segments above $f=1$, we add a height $h$ and an offset $w$ to each $x$. Let $\mathcal Q_p(\mathbf c)$ consist of a base point $*$ and all triples
\begin{equation*}
 (h,x,w),\quad 0<h\le1,\quad x\in N_p(\mathbf c),\quad
 w\in Y,\quad \|w\|\le b(x).
\end{equation*}
For $q=(h,x,w)$ and $q'=(k,x',w')$, let $d(q,*)=h$ and
\begin{equation}\label{model}
 d(q,q'):=\min\big\{\max\{|h-k|,d(x,x'),\|w-w'\|\},\,h+k\big\}.
\end{equation}
This is the quotient of the maximum metric obtained by collapsing the level $h=0$ to $*$. The term $h+k$ is the distance via $*$. The free spaces that enter the decomposition are
\begin{equation*}
 \mathcal L_p(\mathbf c):=\F(\mathcal Q_p(\mathbf c)),\quad
 \mathcal L(\mathbf c):=\Big(\bigoplus_{p\ge1}\mathcal L_p(\mathbf c)\Big)_{\ell_1}.
\end{equation*}
Both spaces have density at most $\kappa$. Indeed, rational heights and offsets from a dense set of size at most $\kappa$ in each ball give a dense set of triples. Finite rational linear combinations of their evaluations are dense in each summand, and finite sums of these combinations are dense in $\mathcal L(\mathbf c)$.

We shall recover $\mathcal E_p(\mathbf c)$ from the points at height one with zero offset. In Section~\ref{sec:ordinals} we shall also need to compare tuples in different summands by contractions that preserve heights, offsets and Hilbert space coordinates.

\begin{lemma}\label{summand}
The identity on $\mathcal E_p(\mathbf c)$ factors through $\mathcal L_p(\mathbf c)$ with the product of the norms at most two. Every map $T(\mathbf c)\to T(\mathbf d)$ preserving the root, parents and edge colours induces a linear contraction
\begin{equation*}
 \mathcal L_p(\mathbf c)\longrightarrow\mathcal L_p(\mathbf d)
\end{equation*}
which acts on evaluations at triples by changing only the node of $x$.
\end{lemma}
\begin{proof}
Write $N:=N_p(\mathbf c)$ and let $o$ be its base point. Since $\operatorname{diam}N\le1$, \eqref{model} makes $x\mapsto(1,x,0)$ an isometry. Changing the base point of the image to $(1,o,0)$ and extending scalar Lipschitz functions gives a linear isometry
\begin{equation*}
 I:\F(N)\longrightarrow\mathcal L_p(\mathbf c),\quad
 I\delta_x=\delta_{(1,x,0)}-\delta_{(1,o,0)}.
\end{equation*}
For the left inverse we use the height as a scalar factor. Define
\begin{equation*}
 g(*)=0,\quad g(h,x,w)=h\delta_x\in\F(N).
\end{equation*}
We have $\|g(h,x,w)\|\le h$ and
\begin{align*}
 \|h\delta_x-k\delta_{x'}\|
 &\le |h-k|\|\delta_x\|+k\|\delta_x-\delta_{x'}\|\\
 &\le |h-k|+d(x,x'),\\
 \|h\delta_x-k\delta_{x'}\|&\le h+k.
\end{align*}
Taking the minimum and using~\eqref{model} gives
\begin{equation*}
 \|\widehat g\|\le2,\quad \widehat g I\delta_x=\delta_x-\delta_o=\delta_x.
\end{equation*}

For the second assertion, let $\phi$ be the given tree map. Define $\Phi:N\to N_p(\mathbf d)$ by
\begin{equation*}
 \tau(\Phi x)=\phi(\tau(x)),\quad q_j(\Phi x)=q_j(x)\quad(j\ge0).
\end{equation*}
The coordinates remain admissible since $\phi$ preserves depths and edge colours. The common initial segment of two paths cannot shorten under $\phi$, so
\begin{equation*}
 \rho(\phi(v),\phi(v'))\le\rho(v,v').
\end{equation*}
By~\eqref{metric} and the choice of the radii,
\begin{equation*}
 d(\Phi x,\Phi x')\le d(x,x'),\quad b(\Phi x)=b(x).
\end{equation*}
It follows from~\eqref{model} that the map
\begin{equation*}
 *\mapsto *,\quad (h,x,w)\mapsto(h,\Phi x,w)
\end{equation*}
is a contraction. Its linearization has the required action.
\end{proof}

We now realize all the spaces $\mathcal L_p(\mathbf c^i)$ simultaneously. Their $\ell_1$-sum has the same complement $\F(A)$ for every family.
\begin{proposition}\label{realize}
Let $(\mathbf c^i)_{i\in R}$ be a family in $\lambda^\omega$ with $|R|\le\kappa$. There is an open set $\Omega_R$, star-shaped about zero, satisfying~\eqref{balls} and
\begin{equation}\label{split}
 \F(\Omega_R)\sim
 \F(A)\oplus_1\Big(\bigoplus_{i\in R}\mathcal L(\mathbf c^i)\Big)_{\ell_1}.
\end{equation}
The isomorphism constants can be chosen independently of the family.
\end{proposition}
\begin{proof}
We extend selected rays of $U$ beyond $f=1$. Retracting each extension to $f=1$ gives the $\F(A)$-coordinate in~\eqref{split}. Each evaluation in a model space will correspond to the difference of the evaluations at a point and its image under the retraction.

For $l=(i,p)$ with $i\in R$ and $p\ge1$, let $N_l:=N_p(\mathbf c^i)$ with base point $o_l$. There are at most $\kappa$ indices $l$, so by Riesz's lemma, as in Lemma~\ref{embed}, we can choose $v_l\in S_Y$ at pairwise distances at least $1/2$. Applying Lemma~\ref{embed} in $Y$ gives
\begin{equation*}
 U_l:N_l\to Y,\quad \Lip(U_l)\Lip(U_l^{-1})\le1024.
\end{equation*}
To place the image of $N_l$ near $v_l$, let
\begin{equation*}
 z_l(x):=v_l+\frac{U_l(x)-U_l(o_l)}{16\Lip(U_l)}\quad(x\in N_l).
\end{equation*}
Since $\operatorname{diam}N_l\le1$, we have $\|z_l(x)-v_l\|\le1/16$, and the distortion estimate gives
\begin{equation*}
 2^{-14}d(x,x')=\frac{d(x,x')}{16\cdot1024}
 \le\|z_l(x)-z_l(x')\|\le\frac{d(x,x')}{16}.
\end{equation*}
Define
\begin{equation*}
 V_l:=\bigcup_{x\in N_l}\big(z_l(x)+b(x)B_Y^\circ\big),
 \quad V:=\bigcup_l V_l,
\end{equation*}
\begin{equation*}
 \Omega_R:=U\cup\{t(u+\theta v):0<t<s,\ v\in V\}.
\end{equation*}
As $1/16+b(x)\le1/16+2^{-18}<1/8$, we have
\begin{equation*}
 V_l\subseteq 2B_Y^\circ,\quad \dist(V_l,V_{l'})\ge\frac{1}{4}\quad(l\ne l').
\end{equation*}
Within one $V_l$, let $D_0:=\|z_l(x)-z_l(x')\|$ for $x\ne x'$. By~\eqref{ball-size},
\begin{equation*}
 \max\{b(x),b(x')\}\le2^{-18}d(x,x')\le D_0/16.
\end{equation*}
For $\|w\|\le b(x)$ and $\|w'\|\le b(x')$ we claim that
\begin{equation}\label{offset}
 \|(z_l(x)+w)-(z_l(x')+w')\|\asymp\max\{d(x,x'),\|w-w'\|\},
\end{equation}
where $\asymp$ denotes two-sided estimates with uniform positive constants. For $x\ne x'$ we have
\begin{equation*}
 \|w-w'\|\le b(x)+b(x')\le\frac{D_0}{8},
\end{equation*}
and hence
\begin{equation*}
 \frac{7}{8}D_0\le\|z_l(x)+w-z_l(x')-w'\|\le\frac{9}{8}D_0.
\end{equation*}
If $x=x'$, both sides of~\eqref{offset} equal $\|w-w'\|$.

By~\eqref{offset}, if $(z_l(x_j)+w_j)_j$ is Cauchy, so is $(x_j)_j$. Since $N_l$ is complete and discrete, $x_j$ is eventually constant. Thus
\begin{equation*}
 \overline V_l=\bigcup_{x\in N_l}\big(z_l(x)+b(x)B_Y\big),
 \quad \overline V=\bigcup_l\overline V_l.
\end{equation*}
The second equality follows from the separation of the sets $V_l$. Each point in $\overline V$ therefore has a unique representation $z_l(x)+w$ with $\|w\|\le b(x)$.

The coordinates $a\mapsto(f(a),v(a))$ give a homeomorphism of $\{f>0\}$ onto $(0,\infty)\times Y$, so $\Omega_R$ is open. Multiplication by a scalar in $(0,1]$ maps the open unit ball and each defining ray segment into themselves. Hence $\Omega_R$ is star-shaped about zero and
\begin{equation*}
 B_X^\circ\subseteq\Omega_R\subseteq s(1+2\theta)B_X.
\end{equation*}
Let $D:=\overline{\Omega_R}$. For $v\in\overline V$ the ray lies in $A$ up to $t=1$, and $t(u+\theta v)\to0$ uniformly in $v$ as $t\downarrow0$. Since $f\le1$ on $A$, taking closures gives $D\setminus A$ in the coordinates $1<t\le s$ and $v\in\overline V$. With $h=(t-1)/(s-1)$ these are precisely the points
\begin{equation*}
 a=x_l(h,x,w):=(1+(s-1)h)\big(u+\theta(z_l(x)+w)\big),
\end{equation*}
where $l=(i,p)$ and $(h,x,w)\in\mathcal Q_p(\mathbf c^i)\setminus\{*\}$. The coordinates $t,v$ determine $h$ and the unique decomposition $v=z_l(x)+w$.

To retract $D$ onto $A$, let
\begin{equation*}
 r(a):=\frac{a}{\max\{1,f(a)\}}\quad(a\in D).
\end{equation*}
This fixes $A$ and sends $x_l(h,x,w)$ to $u+\theta(z_l(x)+w)\in A$. Moreover,
\begin{equation*}
 \|r(a)-r(a')\|\le (1+M)\|a-a'\|,\quad M:=s(1+2\theta).
\end{equation*}
Indeed, $t\mapsto1/\max\{1,t\}$ is $1$-Lipschitz and $\|a'\|\le M$. For $a=x_l(h,x,w)$ we have
\begin{equation}\label{height}
 (s-1)h\le \dist(a,A)\le\|a-r(a)\|\le (s-1)(1+2\theta)h .
\end{equation}
For the lower bound, use $f(a)-f(z)\ge(s-1)h$ for all $z\in A$. The upper bound follows from $\|a-r(a)\|=(s-1)h\|u+\theta v(a)\|$.

To compare distances outside $A$, let $a,a'\in D\setminus A$ and denote their coordinates by $(t,v)$ and $(t',v')$, respectively. Since $1<t,t'\le s$,
\begin{align*}
 \|a-a'\|&\le (1+2\theta)|t-t'|+s\theta\|v-v'\|,\\
 |t-t'|&\le \|a-a'\|,\\
 \theta\|v-v'\|&= \left\|\frac{a}{t}-\frac{a'}{t'}\right\|\le(1+M)\|a-a'\|.
\end{align*}
For distinct indices $l,l'$ we have $\|v-v'\|\ge1/4$, so $\|a-a'\|\ge\theta/(4(1+M))$. For a common index $l$, write $a=x_l(h,x,w)$ and $a'=x_l(k,x',w')$. Combining the preceding inequalities with~\eqref{offset} and $|t-t'|=(s-1)|h-k|$ gives
\begin{equation*}
 \|a-a'\|\asymp H,\quad H:=\max\{|h-k|,d(x,x'),\|w-w'\|\}.
\end{equation*}
All comparison constants depend only on $s$ and $\theta$.

We now split each evaluation into its two coordinates. Take zero as base point in $D$ and $A$, and put
\begin{equation*}
 J\delta_a=
 \begin{cases}
  (\delta_a,0),&a\in A,\\
  (\delta_{r(a)},\ \iota_l\delta_{(h,x,w)}),&a=x_l(h,x,w),
 \end{cases}
\end{equation*}
where $\iota_l$ denotes the inclusion of the $l=(i,p)$ summand in~\eqref{split}. Write $G(a)$ for the second component. For $a,a'\in D\setminus A$ with heights $h,k$ and indices $l,l'$, \eqref{model} and the $\ell_1$-norm give
\begin{equation*}
 \|G(a)-G(a')\|=
 \begin{cases}
 \min\{H,h+k\},& l=l',\\
 h+k,& l\ne l'.
 \end{cases}
\end{equation*}
For $l=l'$ use $H\asymp\|a-a'\|$. For $l\ne l'$ use $h+k\le2$ and $\|a-a'\|\ge\theta/(4(1+M))$. If $a\notin A$ and $a'\in A$, then by~\eqref{height},
\begin{equation*}
 \|G(a)-G(a')\|=h\le(s-1)^{-1}\|a-a'\|.
\end{equation*}
Since $G$ vanishes on $A$, this proves that $G$ is Lipschitz. The Lipschitz estimates for $G$ and $r$ give a bounded linearization $J$ from $\F(D)$ into the sum in~\eqref{split}.

To construct the inverse, let $I_A:\F(A)\to\F(D)$ be the canonical inclusion. For each $l$, define
\begin{equation*}
 g_l(*)=0,\quad
 g_l(h,x,w)=\delta_a-\delta_{r(a)},\quad a=x_l(h,x,w).
\end{equation*}
By~\eqref{height}, $\|g_l(h,x,w)\|\le Ch$ with $C=(s-1)(1+2\theta)$. For triples $q,q'$ with corresponding points $a,a'$, estimating directly and via $*$ gives
\begin{equation*}
 \|g_l(q)-g_l(q')\|
 \le\min\{(1+\Lip(r))\|a-a'\|,C(h+k)\}.
\end{equation*}
Since $\|a-a'\|\asymp H$, \eqref{model} gives $\Lip(g_l)\le C'$ with $C'$ depending only on $s$ and $\theta$. Thus $\|\widehat g_l\|\le C'$ for all $l$ and the series in
\begin{equation*}
 B(\mu,(\nu_l)_l)=I_A\mu+\sum_l\widehat g_l\nu_l
\end{equation*}
converges absolutely and defines a bounded operator into $\F(D)$. For $a=x_l(q)$ we have
\begin{equation*}
 BJ\delta_a=\delta_{r(a)}+(\delta_a-\delta_{r(a)})=\delta_a,
\end{equation*}
\begin{equation*}
 JB(0,\iota_l\delta_q)=J(\delta_a-\delta_{r(a)})=(0,\iota_l\delta_q).
\end{equation*}
On the first summand, $J I_A\mu=(\mu,0)$ and $B(\mu,0)=I_A\mu$. By linearity and density, $BJ$ and $JB$ are the respective identity operators. Since $D$ is the completion of $\Omega_R$, we may identify $\F(D)$ isometrically with $\F(\Omega_R)$.

Finally, choose $b>1$ independently of $R$ so that $bs(1+2\theta)<1+\eta$. Replacing $\Omega_R$ by $b\Omega_R$ and retaining the same notation preserves the isometry class of the free space and makes both inclusions in~\eqref{balls} strict, even for $R=\varnothing$.
\end{proof}

\section{Ordinal sequences and the main results}\label{sec:ordinals}
\subsection*{Choosing the ordinal sequences}

Recall that $\lambda=\kappa^+$. For $E\subseteq\lambda$ we have
\begin{equation*}
 |E|\le\kappa\quad\Longrightarrow\quad\sup E=\bigcup_{\alpha\in E}\alpha<\lambda,
\end{equation*}
since each $\alpha\in E$ has cardinality at most $\kappa$ and so does the union. In particular, this applies to the union of at most $\kappa$ countable sets of ordinals below $\lambda$. We make no assumption on $\kappa^\omega$.

For integers $p\ge1$ and $n\ge0$, a Banach space $Z$ and a tuple $y=(y_a)_{a\in A_0}$ in $Z$, put
\begin{equation*}
 \Sigma_{p,n}(Z,y)
 :=\{\gamma<\lambda:\text{the test \eqref{success} for }(p,n,\gamma)
                         \text{ succeeds at }(Z,y)\}.
\end{equation*}
Two facts will be used repeatedly. A linear contraction $C:Z\to Z'$ gives
\begin{equation*}
 \Sigma_{p,n}(Z,y)\subseteq\Sigma_{p,n}(Z',Cy)
\end{equation*}
by composition, where $Cy=(Cy_a)_{a\in A_0}$. Under the hypotheses of Lemma~\ref{recognize} with $\mathbf c\in\lambda^\omega$, we have $\Sigma_{p,n}(Z,y)=[0,c_n]$ for every $n$.

We shall exclude the corresponding factorizations whenever the summand indexed by $i$ is omitted.

\begin{proposition}\label{select}
Let $W$ be a Banach space of density at most $\kappa$. There are strictly increasing sequences $\mathbf c^i=(c^i_n)_{n\ge0}\in\lambda^\omega$, $i<\lambda$, such that
\begin{equation}\label{spaced}
 \sup_{n\ge0} c^i_n<c^j_0\quad(i<j<\lambda),
\end{equation}
and the following holds. For every $i<\lambda$ and every positive integer $p$, the identity on $\mathcal E_p(\mathbf c^i)$ does not factor, with the product of the norms at most $p$, through
\begin{equation*}
 Z_{\ne i}= W\oplus_1
 \Big(\bigoplus_{j<\lambda,\ j\ne i}\mathcal L(\mathbf c^j)\Big)_{\ell_1}.
\end{equation*}
\end{proposition}

\begin{proof}
At stage $i$ of the recursion we must exclude factorizations through a sum whose later summands have yet to be chosen. We approximate the images of the root evaluations by tuples with finite descriptions, leaving the later sequences free to vary.

\smallskip
\noindent\emph{Finite descriptions.}
Suppose we have chosen $\mathbf c^j$ for every $j<i$. All the summands of
\begin{equation*}
 W_i:=W\oplus_1\Big(\bigoplus_{j<i}\mathcal L(\mathbf c^j)\Big)_{\ell_1}
\end{equation*}
are fixed. Taking finite sums of elements of dense subsets of the summands, we obtain
\begin{equation*}
 \dens W_i\le\max\{\aleph_0,|i|,\dens W,
                 \sup_{j<i}\dens\mathcal L(\mathbf c^j)\}\le\kappa.
\end{equation*}
Fix a dense subset $D_i\subseteq W_i$ of cardinality at most $\kappa$. For the other coordinates, we allow any finite list of model spaces from Section~\ref{sec:open}.

For integers $q\ge1$ and $m\ge0$, fix a dense subset of $b_{q,m}B_Y$ of cardinality at most $\kappa$. Fix a positive integer $p$ and let $A_0$ be its finite set of root labels. We consider tuples $y=(y_a)_{a\in A_0}$ in spaces of the form
\begin{equation}\label{trial}
 Z':=W_i\oplus_1\Big(\bigoplus_{l=1}^d \mathcal L_{q_l}(\mathbf d^l)\Big)_{\ell_1}
\end{equation}
where $d\ge0$ is finite, $q_1,\ldots,q_d$ are positive integers and $\mathbf d^1,\ldots,\mathbf d^d$ vary in $\lambda^\omega$. A finite description consists of the following data.
\begin{itemize}
\item Record $p,d,(q_l)_{l=1}^d$ and, for each $a\in A_0$, the $W_i$-coordinate of $y_a$, chosen from $D_i$.
\item In each of the $d$ remaining summands, express the coordinates of the $y_a$ as finite rational linear combinations of evaluations at triples. Record the coefficients, the rational heights in $(0,1]$, the offsets chosen from the fixed dense sets and the finite lists of Hilbert space coordinates of the points in $N_{q_l}(\mathbf d^l)$.
\item In each tree, mark every path from the root to a node occurring in a triple. Number the marked nodes consecutively and record the parent of each nonroot node, the node of each triple and the index $m$ and length of each marked segment of a path $0^m1$. Even a proper initial segment consisting entirely of zero-coloured edges must retain its path index, since distinct paths share only the root. A complete path $0^m1$ ends at a node of rank $d^l_m$. At each marked node strictly below that endpoint, either prescribe the rank in $\lambda$ or leave it as a variable.
\end{itemize}
A \emph{realization} supplies the sequences $\mathbf d^l$ and the variable ranks. The endpoint of the path $0^m1$ in the $l$th tree has rank $d^l_m$. Within each attached ordinal tree the ranks decrease strictly along branches, and marked siblings have distinct ranks. The coordinates and offsets must be admissible, and all occurrences of a marked node must refer to the same node.

For $\xi<\lambda$, let $\mathcal P_\xi$ be the set of descriptions at stage $i$, for all positive integers $p$, in which every prescribed rank is below $\xi$. Write $Q_r(q)$ for the finite set $Q_r$ chosen in Section~\ref{sec:trees} at parameter $q$. For fixed $q$ and depth $m$, each coordinate list belongs to the finite product $\prod_{r=0}^m Q_r(q)$, independently of the ordinal sequence. There are only countably many finite tree shapes with integer labels and rational data. Each offset and each $W_i$-coordinate comes from a fixed dense set of cardinality at most $\kappa$, and each prescribed rank has at most $|\xi|$ choices. Since each description uses only finitely many such choices,
\begin{equation*}
 |\mathcal P_\xi|\le\kappa^{<\omega}=\kappa.
\end{equation*}
Neither the sequences $\mathbf d^l$ nor the values of the variable ranks enter this count.

For fixed summands, tuples of the form just described are dense. Indeed, after approximating by finite rational linear combinations of evaluations, we can approximate the height and offset separately at each fixed $x$, since
\begin{equation*}
 \|\delta_{(h,x,w)}-\delta_{(k,x,w')}\|
 \le\max\{|h-k|,\|w-w'\|\}.
\end{equation*}

\smallskip
\noindent\emph{Comparing realizations.}
Let $(Z',y)$ and $(\widetilde Z',\widetilde y)$ be two realizations of the same description in spaces of the form \eqref{trial}. Suppose that
\begin{equation*}
 d^l_m\le\widetilde d^l_m\quad(1\le l\le d,\ m\ge0)
\end{equation*}
and that every marked ordinal rank in the first realization is
at most its counterpart in the second. We claim that there is
a linear contraction $C:Z'\to\widetilde Z'$ such that
$Cy_a=\widetilde y_a$ for every $a\in A_0$. Thus every ordinal
that passes the test in the first realization also passes it
in the second.

In the $l$th tree, define $\phi_l$ on each path $0^m1$ by matching it node by node with the path of the same index. At its endpoint $v$,
\begin{equation*}
 \rk(v)=d^l_m\le\widetilde d^l_m=\rk(\phi_l(v)).
\end{equation*}
Suppose $\phi_l$ is defined at a node $v$ of the attached ordinal tree and $\rk(v)\le\rk(\phi_l(v))$. For a child $u$ of $v$ choose the child of $\phi_l(v)$ having rank
\begin{equation*}
 \rk(\phi_l(u))=
 \begin{cases}
 \text{the rank of the corresponding marked child},&u\text{ marked},\\
 \rk(u),&u\text{ unmarked}.
 \end{cases}
\end{equation*}
If $u$ is marked, all its ancestors are marked, so the second realization supplies the required child. Otherwise,
\begin{equation*}
 \rk(u)<\rk(v)\le\rk(\phi_l(v)).
\end{equation*}
In either case the child exists and $\rk(u)\le\rk(\phi_l(u))$. This defines $\phi_l$ by induction on depth. All edges below the endpoint have colour zero, and a marked child and an unmarked child may have the same image. By Lemma~\ref{summand}, the induced contractions $C_l$ preserve the recorded coordinates, heights and offsets. Thus
\begin{equation*}
 C(z,(\mu_l)_{l=1}^d)=(z,(C_l\mu_l)_{l=1}^d),\quad
 \|C\|\le1,
\end{equation*}
and $Cy_a=\widetilde y_a$ for every $a\in A_0$, as claimed.

\smallskip
\noindent\emph{Choosing the sequence at stage $i$.}
For a description $P$ with parameter $p$ and an integer $n\ge0$, put
\begin{equation*}
 H(P,n):=\bigcup\{\Sigma_{p,n}(Z',y):(Z',y)\text{ realizes }P\}.
\end{equation*}
The union runs over all admissible realizations. The model sequences vary independently, even for coordinates that will come from the same later summand. Thus $H(P,n)$ is defined before we choose $\mathbf c^i$ or any later sequence. We count descriptions, regardless of how many realizations each has.

For arbitrarily large $c<\lambda$, every $P\in\mathcal P_c$ and every $n\ge0$ satisfy
\begin{equation}\label{closed}
 \sup H(P,n)<\lambda\quad\Longrightarrow\quad \sup H(P,n)<c .
\end{equation}
To see this, choose $\xi_0<\lambda$ above any prescribed ordinal below $\lambda$ and define
\begin{align*}
 B_k&:= \{\sup H(P,n):P\in\mathcal P_{\xi_k},\ n\ge0,\ \sup H(P,n)<\lambda\},\\
 \xi_{k+1}&:= \sup(B_k\cup\{\xi_k\})+1,\quad c:=\sup_{k\ge0}\xi_k.
\end{align*}
Since $|B_k|\le\kappa$ and $\operatorname{cf}(\lambda)=\lambda$ by the observation at the start of this section, we have $\xi_{k+1}<\lambda$ for each $k$, and hence $c<\lambda$. Each $P\in\mathcal P_c$ has only finitely many prescribed ranks, so $P\in\mathcal P_{\xi_k}$ for some $k$. If $\sup H(P,n)<\lambda$, then $\sup H(P,n)\in B_k$ and hence $\sup H(P,n)<\xi_{k+1}<c$. This proves~\eqref{closed}.

We choose $c_0=c^i_0>0$ satisfying~\eqref{closed} and
\begin{equation*}
 c_0>\sup\{c_m^j:j<i,\ m\ge0\}.
\end{equation*}
Having chosen $c_n=c_n^i$, let
\begin{equation*}
 \mathcal U_n:=\{P\in\mathcal P_{c_n}:\sup H(P,n)=\lambda\}.
\end{equation*}
For each $P\in\mathcal U_n$ with parameter $p$, choose a realization $(Z_P,y^P)$ and a $\gamma_P\in\Sigma_{p,n}(Z_P,y^P)$ above $c_n$. These choices depend on $n$. Let $B(P)$ collect all sequence entries and marked ordinal ranks of this realization. Choose $c_{n+1}=c_{n+1}^i$ satisfying~\eqref{closed} and
\begin{equation*}
 c_{n+1}>\sup\Big(\{c_n\}\cup\bigcup_{P\in\mathcal U_n}B(P)\Big).
\end{equation*}
Since $|\mathcal U_n|\le\kappa$ and each $B(P)$ is at most countable, such a choice is possible simultaneously for all $p$.

\smallskip
\noindent\emph{Excluding a factorization.}
Suppose that for some $i$ and $p$ the identity on $\mathcal E_p(\mathbf c^i)$ factors through $Z_{\ne i}$ with product of norms at most $p$. Rescaling the two operators, we obtain
\begin{equation*}
 J:\mathcal E_p(\mathbf c^i)\longrightarrow Z_{\ne i},\quad
 L:Z_{\ne i}\longrightarrow \mathcal E_p(\mathbf c^i),
\end{equation*}
with
\begin{equation*}
 LJ=\Id,\quad\|J\|\le1,\quad\|L\|\le p.
\end{equation*}
Approximate the tuple $(Je_a)_{a\in A_0}$ in the maximum norm. Use elements of $D_i$ in the $W_i$-coordinate and finite rational combinations of the evaluations described above in finitely many coordinates $\mathcal L_{q_l}(\mathbf c^{j_l})$, with $j_l>i$ and the pairs $(j_l,q_l)$ distinct. Let $Z'$ be the sum of $W_i$ and these coordinates. With $\iota:Z'\to Z_{\ne i}$ the inclusion, choose the approximating tuple $y$ in $Z'$ so that
\begin{equation*}
 \max_a\|Je_a-\iota y_a\|<\rho_p.
\end{equation*}
Let $\Pi:Z_{\ne i}\to Z'$ be the coordinate projection.
Since $\iota$ and $\Pi$ are linear contractions and
$\Pi\iota=\Id_{Z'}$, composition with $\iota$ and then
with $\Pi$ gives
\begin{equation*}
 \Sigma_{p,n}(Z',y)
 \subseteq \Sigma_{p,n}(Z_{\ne i},\iota y)
 \subseteq \Sigma_{p,n}(Z',y).
\end{equation*}
Hence, by Lemma~\ref{recognize},
\begin{equation*}
 \Sigma_{p,n}(Z',y)=\Sigma_{p,n}(Z_{\ne i},\iota y)
 =[0,c^i_n]\qquad(n\ge0).
\end{equation*}
The same finite tuple therefore determines every entry of the omitted sequence.

Let $c_n:=c^i_n$ and let $F$ consist of the ranks of all marked nodes strictly below the attachment endpoints in this realization of $y$. Since $F$ is finite and the intervals $[c_n,c_{n+1})$ are pairwise disjoint, we may choose $n$ such that
\begin{equation*}
 F\cap[c_n,c_{n+1})=\varnothing.
\end{equation*}
In the description $P$ of this tuple prescribe the ranks in $F\cap[0,c_n)$ and leave the others variable. Thus $P\in\mathcal P_{c_n}$ and every actual variable rank is at least $c_{n+1}$. By~\eqref{spaced},
\begin{equation*}
 c_{n+1}\le\sup_k c^i_k<c^{j_l}_0\le c^{j_l}_m
 \quad(1\le l\le d,\ m\ge0).
\end{equation*}

Since $(Z',y)$ realizes $P$, we have
\begin{equation*}
 c_n\in\Sigma_{p,n}(Z',y)=[0,c_n]\subseteq H(P,n).
\end{equation*}
If $\sup H(P,n)<\lambda$, then \eqref{closed} gives $\sup H(P,n)<c_n$, a contradiction. Hence $P\in\mathcal U_n$.

Compare the two realizations $(Z_P,y^P)$ and $(Z',y)$ of $P$.
The summand $W_i$ is fixed, and the prescribed ranks agree.
In $(Z_P,y^P)$, all entries of the model sequences and all
variable marked ranks are below $c_{n+1}$ by the choice of
$c_{n+1}$. In $(Z',y)$, the corresponding entries are at
least $c_{n+1}$ by \eqref{spaced}, and the variable marked
ranks are at least $c_{n+1}$ by the choice of $n$.
The comparison proved above therefore yields a linear contraction
\begin{equation*}
 C:Z_P\longrightarrow Z',\qquad Cy^P_a=y_a\quad(a\in A_0).
\end{equation*}
Composing the operator for the successful test at $(Z_P,y^P)$ with $C$, we obtain
\begin{equation*}
 \gamma_P\in\Sigma_{p,n}(Z_P,y^P)
 \subseteq\Sigma_{p,n}(Z',y)=[0,c_n],
\end{equation*}
contrary to $\gamma_P>c_n$.
\end{proof}

\subsection*{Complemented embeddings and counting}

We now apply Proposition~\ref{select} to two choices of summands. The open sets use $\mathcal L(\mathbf c)$, whereas the sets with a single accumulation point use
\begin{equation*}
 \mathcal E(\mathbf c):=
 \Big(\bigoplus_{p\ge1}\mathcal E_p(\mathbf c)\Big)_{\ell_1}.
\end{equation*}
In each case the presence of every positive integer $p$ lets us choose $p$ after fixing an embedding and its left inverse.

\begin{lemma}\label{sums}
Let $W$ and $(\mathbf c^i)_{i<\lambda}$ be as in Proposition~\ref{select}. Let $W_0$ be a coordinate summand of $W$, possibly $W$ itself. Choose $\mathcal G=\mathcal L$ or $\mathcal G=\mathcal E$, and put
\begin{equation*}
 H_R=W_0\oplus_1
 \Big(\bigoplus_{i\in R}\mathcal G(\mathbf c^i)\Big)_{\ell_1}
 \qquad (R\in[\lambda]^{\le\kappa}).
\end{equation*}
Then $H_R\ce H_S$ if and only if $R\subseteq S$, and $H_R\ce W$ if and only if $R=\varnothing$. Moreover, for every Banach space $Z$ with $\dens Z\le\kappa$,
\begin{equation}\label{sum-count}
 \left|\bigcup\{R\in[\lambda]^{\le\kappa}:H_R\ce Z\}\right|\le\kappa.
\end{equation}
\end{lemma}
\begin{proof}
The coordinate maps give $H_R\ce H_S$ when $R\subseteq S$, and $H_\varnothing=W_0\ce W$. Fix $i\in R$. For every positive integer $p$ we have operators
\begin{equation*}
 A_p:\mathcal E_p(\mathbf c^i)\to H_R,\qquad
 B_p:H_R\to\mathcal E_p(\mathbf c^i)
\end{equation*}
with $B_pA_p=\Id$, $\|A_p\|\le1$ and $\|B_p\|\le2$. For $\mathcal G=\mathcal E$ these are the coordinate maps. For $\mathcal G=\mathcal L$ we use the isometry and left inverse in the proof of Lemma~\ref{summand} on the $(i,p)$-coordinate.

Suppose $i\notin S$. Both $W$ and $H_S$ embed complementably into $Z_{\ne i}$ from Proposition~\ref{select}. For $W$ and for $H_S$ with $\mathcal G=\mathcal L$ this follows from the coordinate maps. For $\mathcal G=\mathcal E$, take the $\ell_1$-sum of the isometries and left inverses of Lemma~\ref{summand} over $j\in S$ and $p\ge1$, together with the coordinate maps for $W_0$ in $W$. The uniform bound of two on the left inverses makes their sum bounded.

Thus if $H_R\ce H_S$ or $H_R\ce W$, we obtain operators $J:H_R\to Z_{\ne i}$ and $L:Z_{\ne i}\to H_R$ with $LJ=\Id$. For every $p$,
\begin{equation*}
 (B_pL)(JA_p)=\Id_{\mathcal E_p(\mathbf c^i)},\qquad
 \|B_pL\|\|JA_p\|\le2\|J\|\|L\|.
\end{equation*}
Choosing an integer $p>2\|J\|\|L\|$ contradicts Proposition~\ref{select}. This proves both equivalences.

For~\eqref{sum-count}, fix a dense set $D\subseteq Z$ with $|D|\le\kappa$. For each $i$ in the union choose $R$ containing $i$ and operators $J:H_R\to Z$ and $L:Z\to H_R$ with $LJ=\Id$. Take an integer $p>2\|J\|\|L\|$. Then
\begin{equation*}
 J_0=JA_p,\qquad L_0=B_pL,\qquad
 L_0J_0=\Id,\qquad \|J_0\|\|L_0\|<p.
\end{equation*}
The tree $T(\mathbf c^i)$ has more than one node, so $\mathcal E_p(\mathbf c^i)\ne\{0\}$. Rescaling the two maps, we may assume $\|J_0\|=1$ and $\|L_0\|<p$. Write $A_0(p)$ for the finite set of root labels at parameter $p$. Choose $y\in D^{A_0(p)}$ with $\max_a\|J_0e_a-y_a\|<\rho_p$. By Lemma~\ref{recognize},
\begin{equation*}
 c^i_0=\max\Sigma_{p,0}(Z,y).
\end{equation*}
Here the first entry already determines $i$ by~\eqref{spaced}. In Proposition~\ref{select} we needed all entries because the choice of $n$ depended on the finitely many marked ranks. The pair $(p,y)$ therefore identifies $i$, and the number of such pairs is at most
\begin{equation*}
 \sum_{p\ge1}|D|^{|A_0(p)|}\le\kappa .
\end{equation*}
This proves~\eqref{sum-count}.
\end{proof}

\subsection*{Proofs of the main theorems and applications}

\begin{proof}[Proof of Theorem~\ref{many}]
Apply Proposition~\ref{select} with $W=\F(A)\oplus_1\F(X)$. We have $\dens W\le\kappa$ since every subset of $X$ has density at most $\kappa$ and the same bound holds for its free space. Take $W_0=\F(A)$ and $\mathcal G=\mathcal L$ in Lemma~\ref{sums}. For each nonempty $R$, Proposition~\ref{realize} gives an open set $\Omega_R$ satisfying~\eqref{balls} and
\begin{equation*}
 \F(\Omega_R)\sim H_R=
 \F(A)\oplus_1\Big(\bigoplus_{i\in R}\mathcal L(\mathbf c^i)\Big)_{\ell_1}.
\end{equation*}
The positions of the sets $V_l$ may depend on $R$ since we compare the spaces through their direct sums. Lemma~\ref{sums} proves~\eqref{order} for nonempty indices. Moreover, $\F(X)\ce W$, so the same lemma rules out $\F(\Omega_R)\ce\F(X)$ for nonempty $R$.

Let $b>1$ be the dilation chosen at the end of the proof of Proposition~\ref{realize}. Put $\Omega_\varnothing=b B_X^\circ$. By completion and \cite[Corollary~3.3]{K}, $\F(\Omega_\varnothing)\sim\F(X)$. The ball retraction in the introduction gives $\F(X)\ce\F(\Omega_S)$ for every $S$, completing~\eqref{order}. The empty index contributes nothing to the union in~\eqref{open-count}, so~\eqref{sum-count} gives the desired bound.

For every $R$, the choice of $b$ gives
\begin{equation*}
 B_X\subsetneq bB_X\subseteq M_R=\overline{\Omega_R}
 \subseteq bs(1+2\theta)B_X\subsetneq(1+\eta)B_X.
\end{equation*}
The closure $M_R$ is star-shaped about zero since multiplication by any scalar in $[0,1]$ is continuous and preserves $\Omega_R$. Also $\Omega_R\subseteq\operatorname{int}_X M_R\subseteq M_R$, so $M_R=\overline{\operatorname{int}_X M_R}$. The free spaces of $\Omega_R$ and $M_R$ are canonically isometric.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{finite}]
The case $X=\{0\}$ is immediate. If $0<\dim X=n<\infty$, a linear isomorphism onto $\R^n$ preserves nonempty interior and is bi-Lipschitz, so \cite[Corollary~3.5]{K} applies. In infinite dimensions any nonempty $R$ in Theorem~\ref{many} gives a counterexample to \textup{(P)}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{count}]
Put $I=\{1,2,\ldots\}\times\kappa$ and $W=\ell_1(I)$. Apply Proposition~\ref{select} with this $W$ and take $W_0=W$ and $\mathcal G=\mathcal E$ in Lemma~\ref{sums}. We shall realize $H_R$ by placing copies of $N_p(\mathbf c^i)$ near separated centres at distance $2^{-p}$ from zero. Keeping every centre, including the unused ones, will give the same summand $W$ for every $R$.

\smallskip
\noindent\emph{The closed sets.}
As in the proof of Lemma~\ref{embed}, choose $v_\xi\in S_X$, $\xi<\kappa$, at pairwise distances at least $1/2$. Put $t_p=2^{-p}$ and $a_{p\xi}=t_pv_\xi$. By Lemma~\ref{embed}, after translation and rescaling we have maps $h_{pi}:N_p(\mathbf c^i)\to X$ taking the base point to zero and satisfying
\begin{equation*}
 d(x,y)/1024\le\|h_{pi}(x)-h_{pi}(y)\|\le d(x,y).
\end{equation*}
Fix $R$ and choose an injection $j:R\to\kappa$. For $(p,\xi)\in I$ put
\begin{equation*}
 D_{p\xi}=
 \begin{cases}
 a_{p\xi}+(t_p/16)h_{pi}(N_p(\mathbf c^i)),&\xi=j(i),\ i\in R,\\
 \{a_{p\xi}\},&\xi\notin j(R),
 \end{cases}
 \qquad
 K_R=\{0\}\cup\bigcup_{(p,\xi)\in I}D_{p\xi}.
\end{equation*}
Each $D_{p\xi}$ is a singleton or a bi-Lipschitz copy of a complete discrete space, hence closed and discrete. Since the spaces $N_p(\mathbf c^i)$ have diameter at most one, $\|x-a_{p\xi}\|\le t_p/16$ for $x\in D_{p\xi}$. Thus
\begin{equation*}
 15t_p/16\le\|x\|\le17t_p/16 .
\end{equation*}
In particular $K_R\subseteq B_X$. The separation of the centres and the reverse triangle inequality give
\begin{equation*}
 \dist(D_{p\xi},D_{q\zeta})\ge
 \begin{cases}
 t_p/2-2t_p/16=3t_p/8,&q=p,\ \zeta\ne\xi,\\
 15t_p/16-17t_p/32=13t_p/32,&q>p.
 \end{cases}
\end{equation*}
A sequence in $K_R$ converging to a nonzero point eventually meets only finitely many levels $p$. By the separation estimates it then stays in one $D_{p\xi}$ and is eventually constant. Thus $K_R$ is closed and has no nonzero accumulation point. For fixed $\xi$, the centres $a_{p\xi}$ tend to zero.

\smallskip
\noindent\emph{The direct sum.}
Let $G_{p\xi}=\F(D_{p\xi},a_{p\xi})$, with evaluations denoted by $\delta_x^{p\xi}$. Write $e_{p\xi}$ for the unit vectors of $W$ and $\iota_{p\xi}$ for the coordinate inclusions into the sum of the $G_{p\xi}$. Define
\begin{equation*}
 \Phi:K_R\longrightarrow W\oplus_1
 \Big(\bigoplus_{(p,\xi)\in I}G_{p\xi}\Big)_{\ell_1}
\end{equation*}
by $\Phi(0)=0$ and
\begin{equation*}
 \Phi(x)=(t_pe_{p\xi},\iota_{p\xi}\delta_x^{p\xi})
 \qquad(x\in D_{p\xi}).
\end{equation*}
The map is isometric on each $D_{p\xi}$ and $\|\Phi(x)\|\le17t_p/16$ there. For points in distinct sets with $p\le q$, the distance between their images is at most $17(t_p+t_q)/16$ and their distance in $X$ is at least $3t_p/8$. For pairs involving zero the ratio is at most $17/15$. Hence $\Lip(\Phi)\le17/3$.

Writing $\delta_x$ for the evaluation in $\F(K_R,0)$, define an operator $B$ in the reverse direction by
\begin{equation*}
 B(e_{p\xi},0)=t_p^{-1}\delta_{a_{p\xi}},\qquad
 B(0,\iota_{p\xi}\delta_x^{p\xi})=\delta_x-\delta_{a_{p\xi}} .
\end{equation*}
The first images have norm one. On each $G_{p\xi}$ the second formula linearizes an isometry taking the centre to zero. Thus $\|B\|\le1$ by the $\ell_1$-sum norm. We have $B\widehat\Phi\delta_x=\delta_x$ for every $x\in K_R$. Since $\Phi(a_{p\xi})=(t_pe_{p\xi},0)$, the reverse composition fixes the unit vectors of $W$ and every coordinate evaluation. By density, $B$ and $\widehat\Phi$ are inverses.

The unused centres contribute zero spaces $G_{p\xi}$. For $\xi=j(i)$ the map $x\mapsto a_{p\xi}+(t_p/16)h_{pi}(x)$ induces, after multiplying its linearization by $16/t_p$, an isomorphism from $\mathcal E_p(\mathbf c^i)$ onto $G_{p\xi}$ of norm at most one and inverse norm at most $1024$. These bounds are uniform in $p$ and $i$, so regrouping the summands gives
\begin{equation*}
 \F(K_R)\sim W\oplus_1
 \Big(\bigoplus_{i\in R}\mathcal E(\mathbf c^i)\Big)_{\ell_1}=H_R.
\end{equation*}
Lemma~\ref{sums} gives~\eqref{closed-order} and~\eqref{bound}. Applying~\eqref{closed-order} to the sets $R_f$ defined after Theorem~\ref{many} gives the stated antichain.
\end{proof}
We can also choose an antichain whose members do not embed complementably into any of a prescribed family of spaces.
\begin{corollary}\label{universal}
Let $X,\kappa$ and $\eta$ be as in Theorem~\ref{many}, and let $(Z_\xi)_{\xi\in\Gamma}$ be a family of Banach spaces with $|\Gamma|\le\kappa$ and $\dens Z_\xi\le\kappa$ for all $\xi\in\Gamma$. There are $2^\kappa$ open sets satisfying~\eqref{balls}, star-shaped about zero, whose free spaces are pairwise incomparable under complemented embeddings. None of these free spaces embeds complementably into any $Z_\xi$. The same incomparability and avoidance conclusions hold for the closures and for a family of $2^\kappa$ closed subsets of $B_X$ with zero as their only accumulation point.
\end{corollary}
\begin{proof}
By~\eqref{open-count},
\begin{equation*}
 E:=\bigcup_{\xi\in\Gamma}\bigcup\{R\in[\lambda]^{\le\kappa}:
           \F(\Omega_R)\ce Z_\xi\}
 \quad\text{satisfies}\quad |E|\le\kappa.
\end{equation*}
Since $|\lambda\setminus E|=\lambda$, we can choose all $\kappa$ pairs in $\lambda\setminus E$ in the construction following Theorem~\ref{many}. The resulting $R_f$ are nonempty, pairwise incomparable and disjoint from $E$. The conclusion follows from the definition of $E$, \eqref{order} and the assertion about closures in Theorem~\ref{many}. For the sets $K_R$ repeat the argument using~\eqref{bound} and~\eqref{closed-order}.
\end{proof}

The existence of a weak-star continuous bounded linear extension operator is equivalent to complementability of the canonical free subspace (see Aliaga and Medina \cite{AM}). We give the short argument for the implication we need. We take zero as the base point and use the weak-star topologies induced by the canonical free spaces.
\begin{corollary}\label{extension}
For every nonempty $R$ in Theorem~\ref{many} and either $A=\Omega_R$ or $A=M_R$, the restriction operator
\begin{equation*}
 R_A:\Lip_0(X)\longrightarrow\Lip_0(A),\quad R_A f=f|_A,
\end{equation*}
has no weak-star continuous bounded linear right inverse. Moreover, $M_R$ is not a Lipschitz retract of $X$.
\end{corollary}
\begin{proof}
Let $J_A:\F(A)\to\F(X)$ be the canonical inclusion, so $R_A=J_A^*$. Suppose $E$ is such a right inverse. For each $\mu\in\F(X)$, the functional $h\mapsto\langle Eh,\mu\rangle$ on $\Lip_0(A)$ is weak-star continuous. Hence there is a unique $S\mu\in\F(A)$ such that
\begin{equation*}
 \langle h,S\mu\rangle=\langle Eh,\mu\rangle\quad(h\in\Lip_0(A)),
 \quad\|S\mu\|\le\|E\|\|\mu\|.
\end{equation*}
By uniqueness, $S:\F(X)\to\F(A)$ is linear, and the estimate shows that it is bounded. Thus $E=S^*$ and
\begin{equation*}
 (SJ_A)^*=R_AE=\Id_{\Lip_0(A)}.
\end{equation*}
It follows that $SJ_A=\Id_{\F(A)}$, contrary to Theorem~\ref{many}. Likewise, the linearization of a Lipschitz retraction of $X$ onto $M_R$ would be a bounded left inverse of $J_{M_R}$.
\end{proof}

We conclude with an application to the bounded approximation property.
\begin{corollary}\label{bap}
Suppose $X$ fails the bounded approximation property (BAP). For every $M\subseteq X$ with nonempty interior, $\F(X)\ce\F(M)$ and both free spaces fail the BAP. In particular, for each $\eta>0$ the free spaces over the open sets and their closures in Theorem~\ref{many} all fail the BAP.
\end{corollary}
\begin{proof}
The ball retraction in the introduction gives $\F(X)\ce\F(M)$, and \cite[Theorem~5.3]{GK} implies that $\F(X)$ fails the BAP. If $J:\F(X)\to\F(M)$ and $L:\F(M)\to\F(X)$ satisfy $LJ=\Id$, then a uniformly bounded net of finite-rank approximations $T_\alpha$ to the identity on $\F(M)$ would give such a net $LT_\alpha J$ on $\F(X)$. Convergence is uniform on compact sets since $J$ maps compact sets to compact sets. This proves the claim, and the last assertion follows from Theorem~\ref{many}.
\end{proof}
\subsection*{AI Statement}
During the preparation of this paper, the authors used AI tools to assist in developing proof strategies and improving the language and exposition. GPT-6.3 Astra was used to assist in completing the proofs. Suggestions from these AI interactions were subsequently examined, reformulated, incorporated into the manuscript, and independently verified by the authors. The authors take full responsibility for all mathematical content in the final manuscript.


\begin{thebibliography}{99}

\bibitem{AACD} F. Albiac, J. L. Ansorena, M. C\'uth and M. Doucha,
\emph{Lipschitz free spaces isomorphic to their infinite sums and geometric applications},
Trans. Amer. Math. Soc. \textbf{374} (2021), 7281--7312.

\bibitem{A} R. J. Aliaga, \emph{Lipschitz spaces over non-porous sets},
J. Funct. Anal. \textbf{290} (2026), Paper No. 111439.

\bibitem{AM} R. J. Aliaga and R. Medina, \emph{Lipschitz extension and Lipschitz-free spaces over nets in normed spaces},
Int. Math. Res. Not. IMRN \textbf{2026} (2026), no.~23, rnag301.

\bibitem{B} E. Basset, \emph{On the weak-fragmentability index of some Lipschitz-free spaces},
Studia Math. \textbf{283} (2025), 81--104.

\bibitem{BLP} E. Basset, G. Lancien and A. Proch\'azka,
\emph{Diversity of Lipschitz-free spaces over countable complete discrete metric spaces},
Ann. Sc. Norm. Super. Pisa Cl. Sci. (5), published online (2026),
\href{https://doi.org/10.2422/2036-2145.202506_013}{doi:10.2422/2036-2145.202506\_013}.

\bibitem{D} A. Dvoretzky, \emph{Some results on convex bodies and Banach spaces},
in Proc. Internat. Sympos. Linear Spaces (Jerusalem, 1960), Jerusalem Academic Press, Jerusalem, 1961, 123--160.

\bibitem{ES} P. Erd\H{o}s and H. Sachs,
\emph{Regul\"are Graphen gegebener Taillenweite mit minimaler Knotenzahl},
Wiss. Z. Martin-Luther-Univ. Halle-Wittenberg Math.-Natur. Reihe
\textbf{12} (1963), 251--258.

\bibitem{FLR} V. Ferenczi, A. Louveau and C. Rosendal,
\emph{The complexity of classifying separable Banach spaces up to isomorphism},
J. Lond. Math. Soc. (2) \textbf{79} (2009), 323--345.

\bibitem{GK} G. Godefroy and N. J. Kalton, \emph{Lipschitz-free Banach spaces},
Studia Math. \textbf{159} (2003), 121--141.

\bibitem{HLP} P. H\'ajek, G. Lancien and E. Perneck\'a,
\emph{Approximation and Schur properties for Lipschitz free spaces over compact metric spaces},
Bull. Belg. Math. Soc. Simon Stevin \textbf{23} (2016), 63--72.

\bibitem{HN} P. H\'ajek and M. Novotn\'y,
\emph{Some remarks on the structure of Lipschitz-free spaces},
Bull. Belg. Math. Soc. Simon Stevin \textbf{24} (2017), 283--304.

\bibitem{JS} W. B. Johnson and A. Szankowski,
\emph{Complementably universal Banach spaces},
Studia Math. \textbf{58} (1976), 91--97.

\bibitem{K} P. L. Kaufmann, \emph{Products of Lipschitz-free spaces and applications},
Studia Math. \textbf{226} (2015), 213--227.

\bibitem{Mc} E. J. McShane, \emph{Extension of range of functions},
Bull. Amer. Math. Soc. \textbf{40} (1934), 837--842.

\bibitem{O} OpenAI, \emph{A uniformly discrete counterexample to bounded
approximation in Lipschitz-free spaces},
\href{https://github.com/openai/math/tree/main/preprints/Failure-of-Bounded-Approximation-in-a-Lipschitz-Free-Space-over-a-Uniformly-Discrete-Metric-Space-September-26-2026}{preprint}, September 26, 2026.

\end{thebibliography}
\end{document}